\documentclass[11pt]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Cs}{\C^{*}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\mldeg}{\operatorname{mldeg}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Conf}{\operatorname{Conf}}
\newcommand{\Tor}{\mathbb{T}}

\title[ML degrees: slicing at vertices of higher degree]{Maximum likelihood degrees of discrete graphical models: slicing at vertices of higher degree}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
Let $G$ be a graph and $v$ a vertex of $G$ with $X$ states. We prove that the maximum likelihood degree of the discrete graphical model on $G$ is a signed integral, with respect to the Euler characteristic, of $\gamma^{X}$ over the parameters of the model on $G-v$, where $\gamma(T)$ is the signed Euler characteristic of the complement of the multilinear hypersurface defined by the marginal tensor $T$ on the neighbors of $v$. For a vertex of degree two this is the beta-invariant formula of our earlier work. We evaluate the integral at hubs of complete bipartite graphs and at a vertex of $K_4$. This gives closed formulas for $K_{2,N}$ with hubs of sizes $2$ and $d$ for small $N$, for $K_{2,3}$ with binary middle vertices and hubs of sizes $3$ and $d$, and for $K_4$ with vertex sizes $(X,2,2,2)$ and $(X,3,2,2)$. The proofs combine a pushforward lemma through matrices of any rank, a boundary formula for $2\times2\times2$ tensors, and exact Euler characteristics of strata of toric and affine arrangements.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A discrete graphical model on a graph $G$ consists of the joint distributions of random variables indexed by the vertices of $G$ that factor as a product of functions of the pairs of variables joined by edges~\cite{Lauritzen}. Its maximum likelihood degree is the number of complex critical points of the likelihood function on the model for generic data~\cite{CHKS,Huh}; for graphical models with clique potentials, the maximum likelihood estimate is a rational function of the data exactly when $G$ is chordal~\cite[Prop.~4.18]{Lauritzen}, \cite[Thm.~4.4]{GMS}.

In~\cite{SivarajanSP} we showed that, for a vertex $v$ of degree two with $X$ states, $\mldeg(G)$ is a signed Euler-characteristic integral of $\beta(M_A)^X$ over the parameters of the model on $G-v$, where $A$ is the marginal on the two neighbors of $v$. This handles graphs of treewidth two whose vertices of degree two have binary neighbors. Here we remove the restriction on the degree. Let $v$ have neighbors $u_1,\dots,u_n$ of sizes $d_1,\dots,d_n$, and let $T(\varphi)\in\C^{d_1}\otimes\dots\otimes\C^{d_n}$ be the marginal tensor of the model on $G-v$. Then (Theorem~\ref{thm:slice})
\[
\mldeg(G)=(-1)^{\dim\Phi'}\int_{\Phi'}\gamma\bigl(T(\varphi)\bigr)^X\,d\chi(\varphi),
\]
where $\gamma(T)$ is, up to sign, the Euler characteristic of the complement of the multilinear hypersurface $\{T(y^1,\dots,y^n)=0\}$ in the product of the tori of the $\PP^{d_i-1}$. For $n=2$ this is $\beta(M_A)$. Thus $\mldeg(G)$ is again an exponential polynomial in $X$, and its bases are the values of $\gamma$, which is the maximum likelihood degree of a very affine variety.

To evaluate the integral we use three tools: the pushforward of the uniform measure on the torus of $\PP^{J-1}$ through an $r\times J$ matrix (Lemma~\ref{lem:Pr}), which extends the case $r=2$ of~\cite{SivarajanSP}; a description of $\gamma$ on $2\times2\times2$ tensors in terms of the boundary of the hypersurface (Section~\ref{sec:222}); and exact formulas for Euler characteristics of strata of toric and affine arrangements, which reduce the remaining integrals to finite computations (Section~\ref{sec:engines}). We obtain the following.
\begin{itemize}
\item For $K_{2,N}$ with hubs of sizes $2$ and $d$ and other vertices of any sizes, $\gamma=(N-1)e_N(m)-e_{N-1}(m)+2-\Pi$ in terms of the numbers $m_i$ of distinct points at the middle vertices and the number $\Pi$ of multiplicative coincidences (Proposition~\ref{prop:hub2}), and closed formulas for small $N$ (Table~\ref{tab:hub2}); for instance, binary middles give $\mldeg K_{2,3}(2,d)=38\cdot6^d-80\cdot5^d+56\cdot4^d-16\cdot3^d-16\cdot2^d+29$.
\item For $K_{2,3}$ with hubs of sizes $3$ and $d$ and binary middles (Theorem~\ref{thm:hub3}),
\[
\mldeg=16458\cdot6^d-52728\cdot5^d+57408\cdot4^d-19704\cdot3^d-4296\cdot2^d+2965.
\]
\item For $K_4$ with vertex sizes $(X,e,2,2)$ for $e=2,3$ (Theorems~\ref{thm:k4binary} and~\ref{thm:k4}),
\[
5\cdot6^X-4\cdot5^X-3\cdot4^X+3\cdot2^X-1\quad\text{and}\quad260\cdot12^X-468\cdot11^X+\dots+7\cdot2^X-1.
\]
Here $\gamma$ is the Euler characteristic of the complement of $e$ torus translates of a conic, and the proof for $e=3$ involves a stratum fibered in curves of genus one.
\end{itemize}
The largest bases $6$ and $12$ are the generic values of $\gamma$ for tensors of formats $2\times2\times2$ and $3\times2\times2$ (Remark~\ref{rem:slice}).

All results are proved. The proofs in Sections~\ref{sec:hub2} and~\ref{sec:hub3} include finite exact computations by the methods of Section~\ref{sec:engines}, and the proof in Section~\ref{sec:k4} locates finitely many special fibers by computer algebra over $\mathbb Q$. Point counts over finite fields and numerical monodromy computations of the maximum likelihood degree appear only as independent checks. Cycles with no binary vertex remain open (Section~\ref{sec:open}). Code that reproduces the computations in this paper is available at \url{https://github.com/shankarsivarajan/discrete-graphical-ml-degree}.

\section{Preliminaries}\label{sec:prelim}

We follow the conventions of~\cite{SivarajanSP}, which we recall briefly.

\subsection{Graphical models and maximum likelihood degree}
Let $G$ be a finite simple graph without isolated vertices, and let each vertex $w$ have $X_w\ge1$ states, labeled $0,\dots,X_w-1$. A cell is a tuple $x=(x_w)_w$ of states, and $x_F$ is its restriction to $F\subseteq V(G)$. The graphical model $\mathcal M_G\subseteq\PP^{\prod_wX_w-1}$ is the closure of the image of $(\theta_e)_{e\in E(G)}\mapsto\bigl(\prod_e\theta_e(x_e)\bigr)_x$, with $\theta_e\in(\Cs)^{X_{e_1}\times X_{e_2}}$ for each edge $e=\{e_1,e_2\}$. Let $\mathcal H$ be the union of the coordinate hyperplanes and $\{\sum_xp_x=0\}$. The maximum likelihood degree $\mldeg(G)$ is the number of complex critical points of $\sum_xu_x\log p_x-u_+\log\sum_xp_x$ (where $u_+=\sum_xu_x$) on the smooth locus of $\mathcal M_G\setminus\mathcal H$ for generic data $u$~\cite{CHKS,Huh}.

\subsection{Euler characteristics}
We use the Euler characteristic $\chi$ of complex algebraic varieties, integration of constructible functions with respect to it, and pushforward along morphisms, $\pi_*f(b)=\int_{\pi^{-1}(b)}f\,d\chi$; Fubini's theorem holds~\cite[\S\S1--3, Thm.~3.A]{Viro}. If $\Cs$ acts freely on $Y$ preserving the fibers of $\pi$, then $\pi_*\one_Y=0$. For $d\ge1$ let
\[
\Tor_d=(\Cs)^d/\Cs,
\]
the dense torus of $\PP^{d-1}$, of dimension $d-1$. For a tensor $T\in\C^{d_1}\otimes\dots\otimes\C^{d_n}$ the condition $T(y^1,\dots,y^n)\ne0$ is well defined on $\Tor_{d_1}\times\dots\times\Tor_{d_n}$, because $T$ is multilinear. We use two lemmas from~\cite{SivarajanMLD}.

\begin{lemma}[{\cite[Lemma~3.3]{SivarajanMLD}}]\label{lem:TS}
For $k=1,\dots,K$ let $Y_k$ be a variety with an algebraic $\Cs$-action and $g_k\colon Y_k\to\C$ a regular function with $g_k(\lambda\cdot y)=\lambda g_k(y)$. Put $\chi^0_k=\chi(g_k^{-1}(0))$ and $\chi^1_k=\chi(g_k^{-1}(1))$. Then $\chi^0_k=\chi(Y_k)$ and
\[
\chi\Bigl(\Bigl\{y\in\prod_kY_k:\sum_kg_k(y_k)=1\Bigr\}\Bigr)=\prod_k\chi^0_k-\prod_k(\chi^0_k-\chi^1_k).
\]
\end{lemma}

\begin{lemma}[{\cite[Lemma~3.4]{SivarajanMLD}}]\label{lem:arr}
Let $v_1,\dots,v_m\in\C^r$ span $\C^r$, let $M$ be their matroid, and let $\mathcal U\subseteq\PP^{r-1}$ be the complement of the hyperplanes $\{v_j\cdot x=0\}$. Then $\chi(\mathcal U)=(-1)^{r-1}\beta(M)$, where $\beta$ is Crapo's beta invariant~\cite{Crapo}.
\end{lemma}

\subsection{Corner coordinates}
Write $[X_w]=\{0,\dots,X_w-1\}$. The faces of $G$ are $\emptyset$, the vertices, and the edges. For a face $F$ let $\theta_F\colon\prod_{w\in F}[X_w]\to\Cs$ satisfy $\theta_F(x_F)=1$ whenever some coordinate of $x_F$ is $0$; these functions form a torus of dimension $\prod_{w\in F}(X_w-1)$.

\begin{lemma}[{\cite[Lemma~2.1]{SivarajanSP}}]\label{lem:corner}
The map $(\theta_F)_F\mapsto p$, $p(x)=\prod_F\theta_F(x_F)$, is an isomorphism from the product of these tori onto the dense torus $\Phi_G$ of the affine cone over $\mathcal M_G$.
\end{lemma}

\section{Slicing at a vertex of any degree}\label{sec:slice}

Let $v$ be a vertex of $G$ with neighbors $u_1,\dots,u_n$, and let $H=G-v$. We call the $u_i$ the terminals of $H$, and write $d_i=X_{u_i}$ and $X=X_v$.

\begin{definition}\label{def:marginal}
Let $\Phi'_H$ be the torus of corner coordinates $(\theta_F)_F$, as in Section~\ref{sec:prelim}, for the faces $F$ of $H$ other than $\emptyset,\{u_1\},\dots,\{u_n\}$, and for $\theta\in\Phi'_H$ put $\varphi(x)=\prod_F\theta_F(x_F)$, where $x$ runs over the states of $H$; we identify $\theta$ with $\varphi$. If $H$ has no isolated vertices, $\Phi'_H$ is the subtorus of $\Phi_H$ on which $\theta_\emptyset=\theta_{u_1}=\dots=\theta_{u_n}=1$; in general $H$ may have isolated vertices (neighbors of $v$ of degree one), which is harmless because $\Phi_H$ is not used. For $\varphi\in\Phi'_H$ the marginal tensor is
\[
T(\varphi)_{j_1\cdots j_n}=\sum_{x:\,x_{u_i}=j_i\ (i=1,\dots,n)}\varphi(x)\ \in\ \C^{d_1}\otimes\dots\otimes\C^{d_n}.
\]
Its entries may vanish. For a tensor $T$ put
\[
\Gamma(T)=\chi\bigl(\{y\in\Tor_{d_1}\times\dots\times\Tor_{d_n}:T(y^1,\dots,y^n)\ne0\}\bigr),\qquad\gamma(T)=(-1)^{\sum_i(d_i-1)}\,\Gamma(T).
\]
\end{definition}

The function $\gamma$ is invariant under the action of the diagonal tori $(\Cs)^{d_1}\times\dots\times(\Cs)^{d_n}$ on tensors, which rescales the coordinates $y^i$, and it is constructible on the space of tensors, being up to sign the pushforward of the indicator function of the subvariety $\{(T,y):T(y)\ne0\}$ along the projection to $T$~\cite[\S3]{Viro}; so $\varphi\mapsto\gamma(T(\varphi))$ is constructible on $\Phi'_H$.

\begin{theorem}\label{thm:slice}
For every $X\ge1$,
\[
\mldeg(G)=(-1)^{\dim\Phi'_H}\int_{\Phi'_H}\gamma\bigl(T(\varphi)\bigr)^{X}\,d\chi(\varphi).
\]
\end{theorem}

\begin{proof}
\emph{Chart.} The faces of $G$ are those of $H$ together with $\{v\}$ and the edges $\{u_i,v\}$, $i=1,\dots,n$. In corner coordinates for $G$ (Lemma~\ref{lem:corner}) write
\[
p(x,k)=\varphi(x)\prod_{i<n}b^{(i)}_{x_{u_i},k}\;c_{x_{u_n},k},\qquad b^{(i)}_{jk}=\theta_{u_i}(j)\,\theta_{u_iv}(j,k),\quad c_{jk}=\theta_\emptyset\,\theta_v(k)\,\theta_{u_n}(j)\,\theta_{u_nv}(j,k),
\]
with $\varphi\in\Phi'_H$ and $k$ the state of $v$. Every face of $G$ occurs exactly once in this product. By Lemma~\ref{lem:corner} for a single edge, $(\theta_{u_i},\theta_{u_iv})\mapsto b^{(i)}$ is an isomorphism onto $\{b^{(i)}_{0k}=1\}\cong(\Cs)^{(d_i-1)X}$, and $(\theta_\emptyset,\theta_v,\theta_{u_n},\theta_{u_nv})\mapsto c$ is an isomorphism onto $(\Cs)^{d_nX}$. Hence, by Lemma~\ref{lem:corner} for $G$,
\[
\Phi_G\cong T':=\Phi'_H\times\prod_{i<n}(\Cs)^{(d_i-1)X}\times(\Cs)^{d_nX},\qquad D':=\dim T'=\dim\Phi'_H+\Bigl(\sum_id_i-n+1\Bigr)X.
\]
As in~\cite[Lemma~3.1]{SivarajanMLD}, a point of $\mathcal M_G\setminus\mathcal H$ has a unique representative in $\Phi_G$ with $\sum p=1$. Summing $p(x,k)$ over the states $x$ of $H$ with $x_{u_i}=j_i$ gives $T(\varphi)_j$, so
\[
\mathcal M_G\setminus\mathcal H\cong V=\{f=1\}\subseteq T',\qquad f=\sum_{k=0}^{X-1}T(\varphi)\bigl(b^{(1)}_{\cdot k},\dots,b^{(n-1)}_{\cdot k},c_{\cdot k}\bigr).
\]
The function $f$ is homogeneous of degree one in $c$, so by Euler's relation $\sum c_{jk}\partial f/\partial c_{jk}=f=1$ on $V$; hence $df\ne0$ on $V$, and $V$ is a smooth closed subvariety of the torus $T'$ of dimension $D'-1$. Hence $\mathcal M_G\setminus\mathcal H$ is a smooth very affine variety; by Huh's theorem~\cite[Thm.~1]{Huh}, its maximum likelihood degree is the signed Euler characteristic, $\mldeg(G)=(-1)^{D'-1}\chi(V)$.

\emph{Fibers.} Over $\varphi\in\Phi'_H$ the fiber of $V\to\Phi'_H$ is $\{\sum_kg(y_k)=1\}\subseteq Y^X$, where
\[
Y=\prod_{i<n}\{y\in(\Cs)^{d_i}:y_0=1\}\times(\Cs)^{d_n},\qquad g(y)=T(\varphi)(y^1,\dots,y^n),
\]
and $g$ is homogeneous of degree one for the free action of $\Cs$ on the last factor. Here $\chi(Y)=0$, so by Lemma~\ref{lem:TS} the fiber has Euler characteristic $-(-\chi^1)^X$ with $\chi^1=\chi(g^{-1}(1))$. The action of $\Cs$ on $\{g\ne0\}\subseteq Y$ is free and each orbit meets $g^{-1}(1)$ exactly once, so $g^{-1}(1)\cong\{g\ne0\}/\Cs$. Normalizing $y_0=1$ is a section of $(\Cs)^{d_i}\to\Tor_{d_i}$, so $Y/\Cs\cong\prod_i\Tor_{d_i}$, and under this isomorphism $\{g\ne0\}/\Cs$ is $\{T(\varphi)(y)\ne0\}$. Hence $\chi^1=\Gamma(T(\varphi))$.

\emph{Sign.} Integrating the fibers over $\Phi'_H$,
\[
\begin{aligned}
\mldeg(G)&=(-1)^{D'-1}\int_{\Phi'_H}-\bigl(-\Gamma\bigr)^X\,d\chi=(-1)^{D'+X}\int_{\Phi'_H}\Gamma^X\,d\chi\\
&=(-1)^{\dim\Phi'_H}\int_{\Phi'_H}\Bigl((-1)^{\sum_id_i-n}\,\Gamma\Bigr)^X\,d\chi,
\end{aligned}
\]
since $D'+X\equiv\dim\Phi'_H+(\sum_id_i-n)X\pmod 2$.
\end{proof}

Grouping by the value of $\gamma$,
\begin{equation}\label{eq:weights}
\mldeg(G)=(-1)^{\dim\Phi'_H}\sum_{s\ge0}\omega(s)\,s^X,\qquad \omega(s)=\chi\bigl\{\varphi\in\Phi'_H:\gamma(T(\varphi))=s\bigr\},
\end{equation}
so for fixed sizes of the other vertices, $\mldeg(G)$ is an exponential polynomial in $X$, and $\sum_s\omega(s)=\chi(\Phi'_H)=0$ if $\dim\Phi'_H>0$. We call $\omega$ the law of $\gamma$, write it as $\{s{:}\,\omega(s)\}$, and identify it with the generating function $\sum_s\omega(s)z^s$.

\begin{remark}\label{rem:slice}
\begin{enumerate}
\item For $n=2$ the marginal is a $d_1\times d_2$ matrix $A$, and $\gamma(A)=\beta(M_A)$ by~\cite[eq.~(3)]{SivarajanSP}, so Theorem~\ref{thm:slice} is~\cite[Thm.~3.2]{SivarajanSP}. For $n=1$ ($v$ is a leaf), $\{T\ne0\}\subseteq\Tor_{d_1}$ is the complement of a hyperplane; if $T$ has no zero entry this is the complement of $d_1+1$ general hyperplanes in $\PP^{d_1-1}$ and $\gamma(T)=1$, and otherwise a coordinate of $y$ is free and $\gamma(T)=0$. Thus the integral in Theorem~\ref{thm:slice} does not depend on $X$, and setting $X=1$ shows $\mldeg(G)=\mldeg(H)$.
\item The set $\{T\ne0\}\subseteq\prod_i\Tor_{d_i}$ is a principal open subset of a torus, hence a smooth very affine variety, and by~\cite{Huh} $\gamma(T)\ge0$ is its maximum likelihood degree.
\item If all $d_i=2$, write $y^i=(1,t_i)$. Then $\gamma(T)=(-1)^n\chi\bigl(\{f_T\ne0\}\cap(\Cs)^n\bigr)$, with $f_T(t)=\sum_{y\in\{0,1\}^n}T_y\,t^y$ multilinear.
\item If $T$ has no zero entries and $f_T$ is nondegenerate with respect to its Newton polytope $\Delta=\prod_i\Delta_{d_i-1}$, then, with $N=\sum_i(d_i-1)$, the hypersurface $\{f_T=0\}\cap(\Cs)^N$ has Euler characteristic $(-1)^{N-1}N!\operatorname{Vol}(\Delta)$~\cite[\S3, Thm.~2]{Khovanskii}, so $\gamma(T)=N!\operatorname{Vol}(\Delta)=N!/\prod_i(d_i-1)!$. For $(d_1,d_2,d_3)=(2,2,2)$ and $(3,2,2)$ this is $6$ and $12$, the largest bases of the formulas in Section~\ref{sec:k4}.
\end{enumerate}
\end{remark}

\begin{example}[the hub slice of $K_{2,3}$]\label{ex:hubslice}
Let $G=K_{2,3}$ with hubs $a$ and $b$ of sizes $e$ and $d$ and binary middles $m_1,m_2,m_3$, and slice at $v=b$, so $n=3$, $d_i=2$, and $H$ is the star at $a$ with leaves $m_i$. On $\Phi'_H$ the free corner coordinates are $\theta_a(x)$ and $\theta_{am_i}(x,1)$ for $x=1,\dots,e-1$, so $\dim\Phi'_H=4(e-1)$, and
\[
T(\varphi)=(1,1)^{\otimes3}+\sum_{x=1}^{e-1}\theta_a(x)\bigotimes_{i=1}^3\bigl(1,\theta_{am_i}(x,1)\bigr),
\]
the all-ones tensor plus $e-1$ independent points of the Segre torus $\mathcal S=\{c\bigotimes_i(1,q_i)\}\cong(\Cs)^4$. Hence
\[
\mldeg K_{2,3}(e,d;2,2,2)=\int_{\mathcal S^{e-1}}\gamma\bigl(\one+\sigma_1+\dots+\sigma_{e-1}\bigr)^d\,d\chi(\sigma).
\]
\end{example}

\section{Pushforward through an \texorpdfstring{$r\times J$}{r x J} matrix}\label{sec:push}

When the marginal is a product of matrices, the integral in Theorem~\ref{thm:slice} is evaluated by pushing the torus of each intermediate vertex forward through the corresponding matrix. For $r=2$ this pushforward is~\cite[Lemma~5.1]{SivarajanSP}; here we treat any rank.

Let $a_1,\dots,a_J\in\C^r$ span $\C^r$, and let $M_a$ be their matroid. Let
\[
\pi\colon\Tor_J\longrightarrow\PP^{r-1}\sqcup\{Z\},\qquad y\longmapsto\Bigl[\sum_ky_ka_k\Bigr],
\]
where $Z$ is an extra point, the image of those $y$ with $\sum_ky_ka_k=0$. This $\pi$ is a constructible map: its restrictions to the closed set $\pi^{-1}(Z)$ and to its complement are morphisms, and pushforward along it is defined fiberwise as in Section~\ref{sec:prelim}. For $z\in\PP^{r-1}$ let $(M_a+z)/z$ be the matroid of the images of the $a_k$ in $\C^r/\C z$, which is $M_a$ extended by $z$ and then contracted by $z$.

\begin{lemma}\label{lem:Pr}
Let $J\ge2$.
\begin{enumerate}
\item If some $a_k=0$, then $\pi_*\one_{\Tor_J}=0$.
\item Otherwise put $\zeta=(-1)^{J-r-1}\beta(M_a)$; this is $0$ if $J=r$, because $M_a$ is then free of rank $J\ge2$. Then
\[
\pi_*\one_{\Tor_J}(z)=(-1)^{J-r}\beta\bigl((M_a+z)/z\bigr)-\zeta\quad(z\in\PP^{r-1}),\qquad\pi_*\one_{\Tor_J}(Z)=\zeta.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Scaling $y_k$ is a free $\Cs$-action on $\Tor_J$ preserving the fibers of $\pi$.

(2) Let $K=\{y\in\C^J:\sum_ky_ka_k=0\}$, of dimension $J-r$, and for $z\in\PP^{r-1}$ let $L_z=\{y\in\C^J:\sum_ky_ka_k\in\C z\}$, of dimension $J-r+1$ because $y\mapsto\sum_ky_ka_k$ is onto $\C^r$. Then $\pi^{-1}(Z)=\PP(K)\cap\Tor_J$ and $\pi^{-1}(z)=(\PP(L_z)\cap\Tor_J)\setminus\pi^{-1}(Z)$, with $K\subseteq L_z$.

The set $\PP(L_z)\cap\Tor_J$ is the complement in $\PP(L_z)$ of the hyperplanes cut out by the restrictions $y_k|_{L_z}$ of the coordinate functions, which span $L_z^*$. By Lemma~\ref{lem:arr} its Euler characteristic is $(-1)^{J-r}\beta(N_z)$, where $N_z$ is the matroid of the $y_k|_{L_z}$. Since $L_z$ is the kernel of the surjection $\C^J\to\C^r/\C z$ whose columns are the images $\bar a_k$ of the $a_k$, the matroid of the coordinate functions restricted to $L_z$ is the dual of the matroid of the $\bar a_k$, that is, $N_z=((M_a+z)/z)^*$. By~\cite[Thm.~IV]{Crapo}, $\beta(N_z)=\beta((M_a+z)/z)$. In the same way, if $J>r$, then $\chi(\PP(K)\cap\Tor_J)=(-1)^{J-r-1}\beta(M_a^*)=\zeta$, and if $J=r$ then $K=0$ and $\pi^{-1}(Z)$ is empty, while $\zeta=0$. The formula follows by additivity.
\end{proof}

\begin{remark}\label{rem:Pr}
\begin{enumerate}
\item For $r=2$, let $m$ be the number of distinct points of $\PP^1$ among the $a_k$; here $m\ge2$ because the $a_k$ span $\C^2$. If $z$ is not one of them, $(M_a+z)/z$ has rank one and no loops, so $\beta=1$; if $z$ is one of them, it has a loop and $\beta=0$; and $\beta(M_a)=m-2$. So Lemma~\ref{lem:Pr} gives $(-1)^J[(m-1)\one_{\PP^1}-\sum_p\delta_p+(2-m)\delta_Z]$, which is~\cite[Lemma~5.1]{SivarajanSP}. The hypothesis $J\ge2$ is needed there as well: for $J=1$ the pushforward is $\delta_{[a_1]}$.
\item Since $\chi(\Tor_J)=0$, integrating Lemma~\ref{lem:Pr} gives $(-1)^{J-r}\int_{\PP^{r-1}}\beta((M_a+z)/z)\,d\chi(z)=(r-1)\zeta$.
\item For $r=J=3$ the map $\pi$ is an isomorphism of $\Tor_3$ onto the complement of the three lines through pairs of the points $[a_k]$, and Lemma~\ref{lem:Pr} gives its indicator function: $\beta((M_a+z)/z)$ is $1$ if $z$ lies on none of these lines, and $0$ otherwise.
\end{enumerate}
\end{remark}

\section{\texorpdfstring{$K_{2,N}$}{K(2,N)} with hubs of sizes \texorpdfstring{$2$}{2} and \texorpdfstring{$d$}{d}}\label{sec:hub2}

Let $N\ge2$ and $G=K_{2,N}$ with hubs $a$ and $b$ of sizes $2$ and $d$, and middle vertices $v_1,\dots,v_N$ of sizes $X_1,\dots,X_N\ge2$. (A middle vertex of size $1$ can be deleted, and $X_i\ge2$ is the hypothesis $J\ge2$ of~\cite[Lemma~5.1]{SivarajanSP}, cf.\ Remark~\ref{rem:Pr}.) We slice at $b$, so $H:=G-b$ is the star at $a$ with leaves $v_i$, and $n=N$, $d_i=X_i$.

In corner coordinates the free coordinates of $\Phi'_H$ are $\theta_a(1)$ and $q_{ik}=\theta_{av_i}(1,k)$ for $k=1,\dots,X_i-1$; put $q_{i0}=1$ and $c=-1/\theta_a(1)$. Then $\dim\Phi'_H=1+\sum_i(X_i-1)$, and the marginal is
\[
T=\bigotimes_i(1,\dots,1)-c^{-1}\bigotimes_i(q_{i0},\dots,q_{i,X_i-1}).
\]
Let $P_i=\{q_{i0},\dots,q_{i,X_i-1}\}\subseteq\Cs$ be the set of distinct values in factor $i$, $m_i=|P_i|$, $e_k$ the elementary symmetric functions of $m_1,\dots,m_N$, and
\[
\Pi=\#\Bigl\{(p_1,\dots,p_N)\in P_1\times\dots\times P_N:\ p_1\cdots p_N=c\Bigr\}.
\]

\begin{proposition}\label{prop:hub2}
$\gamma(T)=(N-1)\,e_N-e_{N-1}+2-\Pi$.
\end{proposition}

For $N=2$ this is $(m_1-1)(m_2-1)+1-\Pi$. When $m_1,m_2\ge2$ it is~\cite[Lemma~4.1]{SivarajanSP}, applied to the matrices with columns $(1,q_{1k})$ and $(1,-c^{-1}q_{2k})$: a common point means $q_{1k}q_{2k'}=c$. When $m_1=1$ (or $m_2=1$), the marginal has rank one, and $1-\Pi$ is its beta invariant: $1$ if it has no zero entry and $0$ otherwise.

\begin{proof}
For $y^i\in\Tor_{X_i}$ put $s_i=\sum_ky^i_k$ and $t_i=\sum_kq_{ik}y^i_k$, so that $T(y)=\prod_is_i-c^{-1}\prod_it_i$. This is the map of~\cite[Lemma~5.1]{SivarajanSP} for the columns $(1,q_{ik})$, whose points are $1/q_{ik}$; we use the coordinate $z_i=t_i/s_i\in\PP^1$ instead, whose special points are the $q_{ik}$, i.e.\ $P_i$. Inverting the coordinate exchanges $0$ and $\infty$, which is harmless below because both get the same value. That lemma gives the pushforward of $\one_{\Tor_{X_i}}$ to $\PP^1\sqcup\{Z\}$ as the constructible function
\[
\mu_i=(-1)^{X_i}\Bigl[(m_i-1)\one_{\PP^1}-\sum_{p\in P_i}\delta_p+(2-m_i)\delta_Z\Bigr].
\]
The condition $T(y)\ne0$ depends only on $z=(z_i)$: it fails if some $z_i=Z$; if all $z_i\in\Cs$ it says $\prod_iz_i\ne c$; otherwise it holds if and only if the $z_i\notin\Cs$ are all $0$ or all $\infty$. Since $P_i\subseteq\Cs$, the function $(-1)^{X_i}\mu_i$ takes the value $m_i-1$ at each of $0$ and $\infty$, and restricts to $\nu_i=(m_i-1)U-\sum_{p\in P_i}\delta_p$ on $\Cs$, where $U=\one_{\Cs}$; note $\int_{\Cs}\nu_i\,d\chi=-m_i$, which we write $\nu_i(\Cs)$. By Fubini's theorem, $(-1)^{\sum_iX_i}\Gamma(T)$ is the sum of three terms. The configurations with some $z_i=0$, none equal to $\infty$, and the rest in $\Cs$ contribute $\prod_i\bigl((m_i-1)-m_i\bigr)-\prod_i(-m_i)=(-1)^N(1-e_N)$, and the same for $\infty$. The configurations in $(\Cs)^N$ contribute $\prod_i\nu_i(\Cs)-(\nu_1*\dots*\nu_N)(c)$, where $*$ is the pushforward along multiplication $(\Cs)^N\to\Cs$. As $U*U=0$ (the fiber is a copy of $\Cs$), $U*\delta_p=U$, and $\delta_p*\delta_{p'}=\delta_{pp'}$,
\[
(\nu_1*\dots*\nu_N)(c)=\sum_i(m_i-1)\prod_{j\ne i}(-m_j)+(-1)^N\Pi=(-1)^{N-1}\bigl(Ne_N-e_{N-1}\bigr)+(-1)^N\Pi.
\]
Adding up, $(-1)^{\sum_iX_i}\Gamma(T)=(-1)^N\bigl[(N-1)e_N-e_{N-1}+2-\Pi\bigr]$; since $\gamma=(-1)^{\sum_i(X_i-1)}\Gamma$, the proposition follows.
\end{proof}

Since $\theta\mapsto-1/\theta$ is an automorphism of $\Cs$, the $c$ and the $q_{ik}$ ($k\ge1$) are coordinates on the torus $\Phi'_H$. In them, $\gamma=F(S(x))$, where $S(x)$ is the set of the characters $q_{ik}/q_{ik'}$ and $c^{-1}\prod_iq_{i\tau_i}$ ($\tau\in\prod_i[X_i]$) that equal $1$ at $x$, and $F(S)$ reads off the $m_i$ from the classes of $k$ identified by $S$ and $\Pi$ from the classes of tuples $\tau$ in $S$. (Only sets of the form $S(x)$, or flats $A$ in Proposition~\ref{prop:toricgen}, matter.) By Theorem~\ref{thm:slice},
\begin{equation}\label{eq:hub2}
\mldeg K_{2,N}(2,d;X_1,\dots,X_N)=(-1)^{1+\sum_i(X_i-1)}\sum_s\omega(s)\,s^d,\qquad \omega(s)=\chi\{\gamma=s\},
\end{equation}
and the law $\omega$ is computed exactly by Proposition~\ref{prop:toricgen}. Table~\ref{tab:hub2} lists the results for small $N$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
$(X_i)$ & $\mldeg K_{2,N}(2,d;X_1,\dots,X_N)$ & $d=2,3,4$\\
\midrule
$(2,2)$ & $6\cdot2^d-11$ & $13,\ 37,\ 85$\\
$(2,3)$ & $24\cdot3^d-54\cdot2^d+37$ & $37,\ 253,\ 1117$\\
$(2,2,2)$ & $38\cdot6^d-80\cdot5^d+56\cdot4^d-16\cdot3^d-16\cdot2^d+29$ & $85,\ 1261,\ 12061$\\
$(2,2,3)$ & $264\cdot10^d-672\cdot9^d+612\cdot8^d-240\cdot7^d-78\cdot6^d$ & $229,\ 8317,\ 169069$\\ & $\quad{}+240\cdot5^d-168\cdot4^d+108\cdot2^d-83$ & \\
$(2,2,2,2)$ & $770\cdot18^d-2464\cdot17^d+2960\cdot16^d-1600\cdot15^d+352\cdot14^d$ & $409,\ 25129,\ 893833$\\ & $\quad{}-32\cdot13^d+16\cdot12^d-2\cdot10^d-152\cdot6^d+320\cdot5^d$ & \\ & $\quad{}-224\cdot4^d+64\cdot3^d+28\cdot2^d-55$ & \\
\bottomrule
\end{tabular}
\caption{$K_{2,N}$ with hubs of sizes $2$ and $d$, for $d\ge1$.}\label{tab:hub2}
\end{table}

The rows with $N=2$ are four-cycles and agree with~\cite[Thm.~6.1]{SivarajanSP}, and the values at $d=2$ agree with the formula $3(N-1)\prod_iQ_i-3e_{N-1}(Q)+4$, $Q_i=2^{X_i}-1$, of~\cite[Cor.~7.8]{SivarajanSP} for $K_{2,N}$ with binary hubs. The row $(2,2,2)$ at $d=3$ gives $1261=\mldeg K_{2,3}(3,2;2,2,2)$, which Section~\ref{sec:hub3} reproduces from the other hub.

\section{Trilinear forms on \texorpdfstring{$(\PP^1)^3$}{(P1)\textthreesuperior}}\label{sec:222}

When the vertex $v$ has three binary neighbors, the integrand of Theorem~\ref{thm:slice} is $\gamma(T)$ for a tensor $T\in\C^2\otimes\C^2\otimes\C^2$. In this section we compute it from the geometry of the surface $T=0$ in $(\PP^1)^3$ and its position relative to the coordinate boundary.

\subsection{The boundary formula}
In factor $i$ we write the coordinates of $\C^2$ as $(u_i,s_i)$, so that $u_i$ has index $0$ and $s_i$ index $1$, and points of $\PP^1$ as $(s_i:u_i)$, with affine coordinate $x_i=s_i/u_i\in\C\cup\{\infty\}$; this is the coordinate $t_i$ of Remark~\ref{rem:slice}(3), and we identify $\Tor_2$ with $\Cs=\PP^1\setminus\{0,\infty\}$. A tensor $T$ is identified with the trilinear form $\sum_yT_y\prod_i(\text{$s_i$ if $y_i=1$, $u_i$ if $y_i=0$})$. For $T\ne0$ let
\[
Z_T=\{x\in(\PP^1)^3:T(x)=0\},
\]
where $T(x)$ is the trilinear form of $T$ evaluated at homogeneous coordinates, and let $B$ be the union of the six planes $\{x_i=0\}$ and $\{x_i=\infty\}$.

\begin{lemma}\label{lem:boundary}
$\gamma(T)=\chi(Z_T\setminus B)$.
\end{lemma}

\begin{proof}
By definition $\gamma(T)=-\chi\bigl((\PP^1)^3\setminus(B\cup Z_T)\bigr)$. Since $(\PP^1)^3\setminus B\cong(\Cs)^3$ has Euler characteristic $0$, this is $-(0-\chi(Z_T\setminus B))$.
\end{proof}

In the same way, for a nonzero $2\times2$ matrix $M$, viewed as a bilinear form on $(\PP^1)^2$ with zero set $Z_M$, and $B$ the union of the four lines $\{x_i=0\}$, $\{x_i=\infty\}$, we have $\gamma(M)=\chi((\PP^1)^2\setminus(B\cup Z_M))=-\chi(Z_M\setminus B)$.

The group $\mathrm{GL}_2^3$ acts on tensors and on $(\PP^1)^3$, and $g$ maps $Z_T$ onto $Z_{gT}$. Applying $g$ to put $T$ in a normal form $\mathcal N$ moves $B$ to six planes $\{x_i=b_i\}$ and $\{x_i=b'_i\}$ with $b_i\ne b'_i$, which we call the boundary points. The strata of the arrangement of these planes are the planes themselves, the twelve lines $\{x_i=c,\ x_j=c'\}$ ($i\ne j$, with $c,c'$ boundary points of factors $i$ and $j$), and the eight corners; two planes of the same factor are disjoint. By inclusion--exclusion,
\begin{equation}\label{eq:incexc}
\gamma(T)=\chi(Z_{\mathcal N})-\sum_{\text{planes }\Sigma}\chi(Z_{\mathcal N}\cap\Sigma)+\sum_{\text{lines }\ell}\chi(Z_{\mathcal N}\cap\ell)-\#\{\text{corners on }Z_{\mathcal N}\}.
\end{equation}

\subsection{Normal forms}
Up to $\mathrm{GL}_2^3$ and permutations of the factors, a nonzero tensor in $\C^2\otimes\C^2\otimes\C^2$ is one of the following: a rank-one tensor; a biseparable tensor $l\otimes M$, with $l$ a linear form in one factor and $M$ a $2\times2$ matrix of rank two in the other two; the tensor
\[
W=s_1u_2u_3+u_1s_2u_3+u_1u_2s_3,\qquad\text{with }Z_W=\{x_1+x_2+x_3=0\};
\]
or the tensor
\[
\mathrm{GHZ}=s_1s_2s_3-u_1u_2u_3,\qquad\text{with }Z_{\mathrm{GHZ}}=\{x_1x_2x_3=1\}.
\]
A tensor is equivalent to $\mathrm{GHZ}$ exactly when its hyperdeterminant is nonzero, and to $W$ when its hyperdeterminant vanishes but all three flattenings have rank two~\cite[Ch.~14, Example~4.5]{GKZ}; see also~\cite[\S10.3.4, Table~10.3.1 and Prop.~10.3.4.1]{Landsberg}, where for $c=2$ the orbits are cases $1$--$6$, the orbit of $W$ is dense in the tangential variety of the Segre variety (case $5$), and that of $\mathrm{GHZ}$ is dense in the secant variety of the Segre variety, which is the whole space (case $6$). We call $0$ and $\infty$ the special points of $\mathrm{GHZ}$ in each factor, and $\infty$ the special point of $W$.

\begin{lemma}[GHZ]\label{lem:ghz}
If $T$ is equivalent to $\mathrm{GHZ}$, then
\[
\gamma(T)=6-P+L-C,
\]
where $P$ is the number of boundary points that are special, $L$ is the number of lines $\{x_i=c,\ x_j=c'\}$ with $\{c,c'\}=\{0,\infty\}$, and $C$ is the number of corners on $Z_{\mathrm{GHZ}}$; a corner $(c_1,c_2,c_3)$ lies on $Z_{\mathrm{GHZ}}$ exactly when all $c_i\in\Cs$ and $c_1c_2c_3=1$, or when the $c_i$ include both $0$ and $\infty$.
\end{lemma}

\begin{proof}
We evaluate the terms of~\eqref{eq:incexc} for $\mathcal N=\mathrm{GHZ}$. The projection of $Z_{\mathcal N}$ to $(x_1,x_2)$ has fiber $\{s_1s_2\,s_3=u_1u_2\,u_3\}$, a single point unless $s_1s_2=u_1u_2=0$, that is, unless $(x_1,x_2)$ is $(0,\infty)$ or $(\infty,0)$, where the fiber is $\PP^1$; so $\chi(Z_{\mathcal N})=4-2+2\cdot2=6$. On the plane $x_1=b$ with $b\in\Cs$, $Z_{\mathcal N}$ is the graph of $x_3=1/(bx_2)$, of Euler characteristic $2$; for $b=0$ it is $\{u_2u_3=0\}$, two lines meeting in a point, of Euler characteristic $3$, and likewise for $b=\infty$. So the planes contribute $12+P$. On the line $x_1=b$, $x_2=c$, $Z_{\mathcal N}$ is the single point $b_sc_s\,s_3=b_uc_u\,u_3$ unless $b_sc_s=b_uc_u=0$, that is, unless $\{b,c\}=\{0,\infty\}$, when it is the whole line; so the lines contribute $12+L$. A corner $(c_1,c_2,c_3)$ lies on $Z_{\mathcal N}$ when $\prod_ic_{i,s}=\prod_ic_{i,u}$: for corners in $(\Cs)^3$ this is $c_1c_2c_3=1$; if some $c_i=0$ and none is $\infty$, the left side vanishes and the right side does not, and symmetrically; if both $0$ and $\infty$ occur, both sides vanish. Hence $\gamma(T)=6-(12+P)+(12+L)-C$.
\end{proof}

\begin{lemma}[W]\label{lem:w}
If $T$ is equivalent to $W$, then
\[
\gamma(T)=5-P+L-C,
\]
where $P$ is the number of boundary points at $\infty$, $L$ is the number of lines whose two boundary points are both $\infty$, and $C$ is the number of corners on $Z_W$; a corner lies on $Z_W$ exactly when its coordinates are finite with sum $0$, or when at least two of them are $\infty$.
\end{lemma}

\begin{proof}
For $\mathcal N=W$ the fiber of $Z_{\mathcal N}\to(x_1,x_2)$ is $\{s_3u_1u_2+u_3(s_1u_2+u_1s_2)=0\}$, a single point unless $u_1u_2=s_1u_2+u_1s_2=0$, which happens only at $(\infty,\infty)$; so $\chi(Z_{\mathcal N})=4-1+2=5$. On the plane $x_1=b$ with $b$ finite, $Z_{\mathcal N}$ is the zero set of the bilinear form with matrix $\left(\begin{smallmatrix}0&1\\1&b\end{smallmatrix}\right)$, which is nondegenerate, so it is a smooth curve of bidegree $(1,1)$ with Euler characteristic $2$; for $b=\infty$ it is $\{u_2u_3=0\}$, with Euler characteristic $3$. So the planes contribute $12+P$. On the line $x_1=b$, $x_2=c$ the form is linear in $(s_3,u_3)$ with coefficients $b_uc_u$ and $b_sc_u+b_uc_s$, which both vanish only for $b=c=\infty$; so the lines contribute $12+L$. A corner with finite coordinates lies on $Z_{\mathcal N}$ when they sum to $0$. If exactly one coordinate, say $c_1$, is $\infty$, the form equals $s_1u_2u_3\ne0$ there. If at least two are $\infty$, every monomial of $W$ vanishes.
\end{proof}

\begin{lemma}[biseparable]\label{lem:bisep}
Let $T=l\otimes M$, with $l$ a nonzero linear form in factor $i$ and $M$ a nonzero $2\times2$ matrix in the other two factors. Then $\gamma(T)=0$ if the zero of $l$ is $0$ or $\infty$, and $\gamma(T)=\gamma(M)=\beta(M_M)$ otherwise.
\end{lemma}

\begin{proof}
In the coordinates of Remark~\ref{rem:slice}(3), $\{f_T\ne0\}\cap(\Cs)^3=(\Cs\setminus\{\text{zero of }l\})\times(\{f_M\ne0\}\cap(\Cs)^2)$. The first factor is $\Cs$ if the zero of $l$ is $0$ or $\infty$, and otherwise it has Euler characteristic $-1$. The value $\gamma(M)=\beta(M_M)$ follows from Remark~\ref{rem:slice}(1).
\end{proof}

\subsection{Decompositions into rank-one terms}
In the applications, $T$ is a sum of rank-one tensors $R=\mu\bigotimes_i(s_i-z_iu_i)$ with $\mu\ne0$, and we call $z_i\in\PP^1$ the zeros of $R$ (with $z_i=\infty$ meaning the form $u_i$). We record three elementary facts.

\begin{lemma}[slices]\label{lem:slices}
If $T=R_1+R_2+R_3$ and $z$ is the zero of $R_k$ in factor $i$, then the restriction of $T$ to $\{x_i=z\}$, a $2\times2$ matrix in the other two factors, is the sum of the restrictions of the other two terms.
\end{lemma}

\begin{lemma}[$2\times2$ decompositions]\label{lem:2x2}
\begin{enumerate}
\item Let $\lambda\ne0$. Then $\lambda xy-1=\sum_{k=1,2}\nu_k(x-p_k)(y-r_k)$ with $\nu_k\ne0$ and all $p_k,r_k$ finite if and only if $p_1r_1\ne0$, $\lambda p_1r_1\ne1$, and
\[
p_2=\frac1{\lambda r_1},\quad r_2=\frac1{\lambda p_1},\quad\nu_1=\frac{-\lambda}{\lambda p_1r_1-1},\quad\nu_2=\frac{\lambda^2p_1r_1}{\lambda p_1r_1-1}.
\]
In particular $p_1r_2=p_2r_1=1/\lambda$, and no zero is $0$.
\item Similarly, $x+y+w=\sum_{k=1,2}\nu_k(x-p_k)(y-r_k)$ with $\nu_k\ne0$ and all $p_k,r_k$ finite if and only if $p_1+r_1+w\ne0$ and
\[
p_2=-r_1-w,\quad r_2=-p_1-w,\quad\nu_2=-\nu_1=\frac1{p_1+r_1+w}.
\]
\item A sum of two rank-one $2\times2$ matrices has rank at most one only if they share a row form or a column form.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) and (2) follow by comparing the coefficients of $1,x,y,xy$. (3) If $a,c$ are independent and $b,d$ are independent, then $a\otimes b+c\otimes d$ has rank two.
\end{proof}

\begin{lemma}[flattenings]\label{lem:flat}
Let $\mathcal N_{(1)}$, the flattening of $\mathcal N$ in factor $1$, have rank two, and let $R=a\otimes w$ be rank one, with $w\in\C^2\otimes\C^2$. If $(\mathcal N-R)_{(1)}$ has rank at most one, then $w$ lies in the row space of $\mathcal N_{(1)}$. The rank-one elements of this row space are $s_2s_3$ and $u_2u_3$ (up to scale) for $\mathcal N=\mathrm{GHZ}$, and $u_2u_3$ (up to scale) for $\mathcal N=W$.
\end{lemma}

\begin{proof}
Write $\mathcal N_{(1)}=x_1y_1^\top+x_2y_2^\top$ with $x_1,x_2$ independent and $y_1,y_2$ spanning the row space. If $w$ is not in their span, then $y_1,y_2,w$ are independent and $\mathcal N_{(1)}-aw^\top$ has the same rank as $[x_1\ x_2\ a]$, which is at least two. The row space of $\mathrm{GHZ}_{(1)}$ is spanned by $s_2s_3$ and $u_2u_3$, and $\alpha s_2s_3+\beta u_2u_3$ has rank one only if $\alpha\beta=0$. The row space of $W_{(1)}$ is spanned by $u_2u_3$ and $s_2u_3+u_2s_3$, and the matrix $\left(\begin{smallmatrix}0&b\\b&a\end{smallmatrix}\right)$ has rank one only if $b=0$.
\end{proof}

\section{Exact Euler characteristics of arrangements}\label{sec:engines}

The integrals in Sections~\ref{sec:hub2} and~\ref{sec:hub3} reduce to integrals over strata of arrangements. Let $\mathcal Y$ be either the torus $(\Cs)^n$ or the affine space $\C^n$, and let $\mathcal E$ be a finite set of closed subvarieties $V_j\subseteq \mathcal Y$, each either a subtorus $\{x^{a_j}=1\}$ with $a_j\in\mathbb Z^n$ (the toric case) or an affine hyperplane $\{a_j\cdot x=b_j\}$ with $a_j\in\mathbb Z^n$, $b_j\in\mathbb Z$ (the affine case). For $x\in \mathcal Y$ let $S(x)=\{j:x\in V_j\}$. Section~\ref{sec:hub3} needs integrands of the following special form, and Section~\ref{sec:hub2} needs general functions of $S(x)$ (Proposition~\ref{prop:toricgen}). Each $j\in \mathcal E$ is marked either as an exclusion or as counted, and for an integer $s_0$ let
\[
f(x)=\begin{cases}s_0-\#\{j\in S(x):j\text{ counted}\}&\text{if $S(x)$ contains no exclusion},\\ \text{undefined}&\text{otherwise}.\end{cases}
\]
We want the law $\omega_f(s)=\chi\{x:f(x)=s\}$, that is, its generating function $\Lambda_f=\sum_s\omega_f(s)z^s\in\mathbb Z[z,z^{-1}]$.

\begin{lemma}\label{lem:mobius}
Put $w_j=-1$ for an exclusion and $w_j=z^{-1}-1$ for a counted $j$, and $V(K)=\bigcap_{j\in K}V_j$ for $K\subseteq \mathcal E$ (so $V(\emptyset)=\mathcal Y$). Then
\[
\Lambda_f=z^{s_0}\sum_{K\subseteq \mathcal E}\chi(V(K))\prod_{j\in K}w_j.
\]
\end{lemma}

\begin{proof}
For a finite set $S$, $\prod_{j\in S}(1+w_j)$ is $0$ if $S$ contains an exclusion and $z^{-\#\{\text{counted }j\in S\}}$ otherwise. Hence $z^{f(x)}$, extended by $0$ where $f$ is undefined, equals $z^{s_0}\sum_{K\subseteq S(x)}\prod_{j\in K}w_j$, and integrating over $\mathcal Y$ and exchanging the sums gives the claim.
\end{proof}

\begin{proposition}[toric case]\label{prop:toric}
In the toric case let $\mathcal T$ be the finite set of points $p\in(\Cs)^n$ such that the vectors $a_j$, $j\in S(p)$, span $\mathbb Q^n$. Then
\[
\Lambda_f=z^{s_0}\sum_{p\in\mathcal T}\ \sum_{K\subseteq S(p),\ \rk K=n}\ \prod_{j\in K}w_j,
\]
where $\rk K$ is the rank of $\{a_j:j\in K\}$. Every coordinate of every $p\in\mathcal T$ is a $\Delta$-th root of unity, where $\Delta$ is the least common multiple of the nonzero $|\det(a_j)_{j\in B}|$ over $n$-element subsets $B\subseteq \mathcal E$.
\end{proposition}

\begin{proof}
$V(K)=\operatorname{Hom}(\mathbb Z^n/\langle a_j:j\in K\rangle,\Cs)$ is a closed subgroup of $(\Cs)^n$. If $\rk K<n$ it is a finite union of cosets of a subtorus of positive dimension, so $\chi(V(K))=0$; if $\rk K=n$ it is finite, and $\chi(V(K))=\#V(K)=\sum_{p\in V(K)}1$. Substituting into Lemma~\ref{lem:mobius} and exchanging the sums gives the formula. A point $p\in\mathcal T$ lies in $V(B)$ for a basis $B\subseteq S(p)$, a group of exponent dividing $|\det(a_j)_{j\in B}|$.
\end{proof}

So $\Lambda_f$ is computed by enumerating the points $p=(e^{2\pi ik_1/\Delta},\dots,e^{2\pi ik_n/\Delta})$, for which $p^{a}=1$ if and only if $a\cdot k\equiv0\pmod\Delta$, and evaluating, for each $p\in\mathcal T$, the weighted sum over spanning subsets of the vectors $a_j$, $j\in S(p)$, by deletion and contraction. If $j_0$ is a loop (its vector is $0$ in the current quotient), the sum for $S$ is $(1+w_{j_0})$ times the sum for $S\setminus j_0$. If $j_0$ is a coloop, it is $w_{j_0}$ times the sum for the contraction $S/j_0$. Otherwise it is the sum for $S\setminus j_0$ plus $w_{j_0}$ times the sum for $S/j_0$. Contraction is computed on integer vectors, by eliminating a pivot coordinate without division, and all ranks and determinants are computed in exact integer arithmetic.

In the toric case, a \emph{layer} is a connected component of some $V(K)$; it is a coset of a subtorus. For a point $p$ let $M(p)$ be the matroid of the vectors $a_j$, $j\in S(p)$, over $\mathbb Q$.

\begin{proposition}[toric case, general integrand]\label{prop:toricgen}
In the toric case let $f(x)=F(S(x))$ for a function $F$ on subsets of $\mathcal E$. Then
\[
\int_{(\Cs)^n}f\,d\chi=\sum_{p\in\mathcal T}\ \sum_{\text{flats }A\text{ of }M(p)}\mu_{M(p)}\bigl(A,S(p)\bigr)\,F(A),
\]
where $\mathcal T$ is as in Proposition~\ref{prop:toric} and $\mu_{M(p)}$ is the M\"obius function of the lattice of flats of $M(p)$.
\end{proposition}

\begin{proof}
For a layer $\mathcal L$ let $S_{\mathcal L}=\{j:\mathcal L\subseteq V_j\}$ and $\mathcal L^\circ=\mathcal L\setminus\bigcup_{\mathcal L'\subsetneq \mathcal L}\mathcal L'$, the union over layers. If $\mathcal L$ is a component of $V(K)$, then $K\subseteq S_{\mathcal L}$ and $\mathcal L\subseteq V(S_{\mathcal L})\subseteq V(K)$, so $\mathcal L$ is also a component of $V(S_{\mathcal L})$.

\emph{Every $x$ lies in $\mathcal L^\circ$ for exactly one layer $\mathcal L$, namely the component $\mathcal L_x$ of $V(S(x))$ through $x$, and $f=F(S_{\mathcal L})$ on $\mathcal L^\circ$.} If $x\in \mathcal L'$ for a layer $\mathcal L'\subsetneq \mathcal L_x$, then $S_{\mathcal L'}\subseteq S(x)$, so $\mathcal L_x\subseteq V(S_{\mathcal L'})$, and $\mathcal L_x$, being connected and containing $x\in \mathcal L'$, lies in the component $\mathcal L'$ of $V(S_{\mathcal L'})$, a contradiction; so $x\in \mathcal L_x^\circ$. If $x\in \mathcal L^\circ$, then $S_{\mathcal L}\subseteq S(x)$, so $\mathcal L_x\subseteq \mathcal L$ by the same argument, and $\mathcal L_x=\mathcal L$. Finally, for $x\in \mathcal L^\circ$ we have $S(x)=S_{\mathcal L}$: if $j\in S(x)\setminus S_{\mathcal L}$, the component of $V(S_{\mathcal L}\cup\{j\})$ through $x$ is a layer strictly contained in $\mathcal L$ and containing $x$.

\emph{Inversion.} The layers form a finite poset under inclusion, and $\mathcal L$ is the disjoint union of the $\mathcal L'^\circ$ for $\mathcal L'\subseteq \mathcal L$. So $\chi(\mathcal L)=\sum_{\mathcal L'\subseteq \mathcal L}\chi(\mathcal L'^\circ)$, and M\"obius inversion gives $\chi(\mathcal L^\circ)=\sum_{\mathcal L'\subseteq \mathcal L}\mu(\mathcal L',\mathcal L)\chi(\mathcal L')$. A layer of positive dimension has $\chi=0$, and a layer of dimension zero is a point $p$ with $\rk S(p)=n$, i.e.\ a point of $\mathcal T$. Hence
\[
\int f\,d\chi=\sum_{\mathcal L} F(S_{\mathcal L})\chi(\mathcal L^\circ)=\sum_{p\in\mathcal T}\ \sum_{\mathcal L\ni p}\mu(\{p\},\mathcal L)\,F(S_{\mathcal L}).
\]

\emph{Layers through $p$.} For a flat $A$ of $M(p)$ let $\mathcal L_A=p\cdot V(A)^0$, where $V(A)^0=\exp\{v\in\C^n:a_j\cdot v=0,\ j\in A\}$ is the identity component of $V(A)$; it is the component of $V(A)$ through $p$. Every layer through $p$ is of this form: a component of $V(K)$ through $p$ has $K\subseteq S(p)$, is $p\cdot V(K)^0$, and $V(K)^0$ depends only on the $\mathbb Q$-span of $\{a_j\}_{j\in K}$, i.e.\ on its closure in $M(p)$. Moreover $\mathcal L_A\subseteq V_j$ if and only if $p^{a_j}=1$ and $a_j$ vanishes on $\{v:a_i\cdot v=0,\ i\in A\}$, i.e.\ $j\in S(p)$ and $a_j\in\operatorname{span}_{\mathbb Q}(a_i)_{i\in A}$; so $S_{\mathcal L_A}=A$. Hence $A\mapsto \mathcal L_A$ is an inclusion-reversing bijection from the flats of $M(p)$ onto the layers through $p$, with $\mathcal L_{S(p)}=\{p\}$. The interval $[\{p\},\mathcal L_A]$ is therefore anti-isomorphic to $[A,S(p)]$, and $\mu(\{p\},\mathcal L_A)=\mu_{M(p)}(A,S(p))$.
\end{proof}

Proposition~\ref{prop:toric} is the case $F(A)=z^{s_0}\prod_{j\in A}(1+w_j)$: expanding the product and using $\sum_{A\supseteq\operatorname{cl}K}\mu(A,S(p))=[\operatorname{cl}K=S(p)]$ recovers the sum over spanning subsets $K$.

\begin{proposition}[affine case]\label{prop:affine}
In the affine case,
\[
\Lambda_f=z^{s_0}\sum_{K\subseteq \mathcal E,\ V(K)\ne\emptyset}\ \prod_{j\in K}w_j.
\]
\end{proposition}

\begin{proof}
A nonempty affine subspace has Euler characteristic $1$.
\end{proof}

The sum is computed by deletion and restriction: it equals the sum without $j_0$ plus $w_{j_0}$ times the corresponding sum for the arrangement restricted to $V_{j_0}$, in which an element $j$ with $V_j\supseteq V_{j_0}$ contributes a factor $1+w_j$ and an element with $V_j\cap V_{j_0}=\emptyset$ is dropped. This computation can be done over any field, and over a field $\mathbb F$ it returns the sum over the $K$ with $\rk_{\mathbb F}(a_j)_{j\in K}=\rk_{\mathbb F}(a_j\mid b_j)_{j\in K}$. We run it over $\mathbb F_\varpi$ for the prime $\varpi=536870909$. This gives the sum over $\mathbb Q$ provided every minor of the augmented matrix $(a_j\mid b_j)_{j\in \mathcal E}$ that is nonzero over $\mathbb Z$ is nonzero modulo $\varpi$. In all our arrangements the entries of $(a_j\mid b_j)$ are in $\{-1,0,1\}$, at most five entries per row are nonzero, and $n\le7$, so the minors have order at most $8$, and by Hadamard's inequality their absolute values are at most $(\sqrt5)^8=625<\varpi$.

\subsection{From boundary formulas to arrangements}\label{sec:models-to-arr}
In Section~\ref{sec:hub3} the integrand is $\gamma=c_0-P+L-C$ (Lemmas~\ref{lem:ghz} and~\ref{lem:w}), integrated over a parameter space times the configurations of the six boundary points, which must avoid a finite set of zeros depending on the parameters. We split the integral according to which boundary points sit at special points ($0$ or $\infty$ for GHZ, $\infty$ for W). In each of these finitely many cases $P$, $L$, and the corners containing a special point are constant, the remaining boundary points are coordinates in $\Cs$ (GHZ) or $\C$ (W), and the exclusions are that a boundary point equals a zero or the other boundary point of its factor, or that a parameter takes a disallowed value; the counted conditions are that a corner with no special coordinate lies on $Z_{\mathcal N}$. In the GHZ models the zeros are monomials in the parameters and $Z_{\mathcal N}\cap(\Cs)^3=\{x_1x_2x_3=1\}$, so all conditions are characters; in the W models they are affine. Each case is therefore an instance of Proposition~\ref{prop:toric} or~\ref{prop:affine}, with $s_0=c_0-P+L-C_{\mathrm{special}}$.

\section{\texorpdfstring{$K_{2,3}$}{K(2,3)} with hubs of sizes \texorpdfstring{$3$}{3} and \texorpdfstring{$d$}{d}}\label{sec:hub3}

\begin{theorem}\label{thm:hub3}
Let $K_{2,3}(3,d)$ have hubs of sizes $3$ and $d$ and three binary middle vertices. For $d\ge1$,
\[
\mldeg K_{2,3}(3,d)=16458\cdot6^d-52728\cdot5^d+57408\cdot4^d-19704\cdot3^d-4296\cdot2^d+2965.
\]
\end{theorem}

For $d=1,2,3$ this is $1$, $1261$, and $74629$. The value $1$ is correct because a vertex with one state can be deleted, which leaves a tree, and $1261=\mldeg K_{2,3}(2,3)$ is given by the hub slice with $e=2$ (Section~\ref{sec:hub2}). Neither value is used in the proof. Two runs of numerical monodromy for $d=3$ found $74629$ and $74628$ solutions; monodromy gives lower bounds, and the second run missed one solution.

\subsection{Reduction}
By Example~\ref{ex:hubslice} with $e=3$, after Hadamard division by the first term, which preserves $\gamma$ and acts freely,
\begin{equation}\label{eq:hub3int}
\mldeg K_{2,3}(3,d)=\int_{(\sigma,\rho)\in\mathcal S^2}\gamma(\one+\sigma+\rho)^d\,d\chi=\sum_g\omega(g)\,g^d,
\end{equation}
where $\mathcal S\cong(\Cs)^4$ is the Segre torus. Equivalently, the integral is over $\mathcal P=\mathcal S^3/\mathcal S$, the ordered triples $(\tau,\sigma,\rho)$ of points of $\mathcal S$ modulo simultaneous Hadamard multiplication. Permuting the three factors and permuting the three terms are automorphisms of $\mathcal P$ that preserve $\gamma$.

A point of $\mathcal S$ is $\mu\bigotimes_i(s_i+q_iu_i)$ with $q_i\in\Cs$, so its zeros $-q_i$ avoid $\{0,\infty\}$; we write $q_i^\sigma$ for the coordinate $q_i$ of a term $\sigma$. In each factor $i$ the three terms $\tau,\sigma,\rho$ have three zeros, and their coincidence pattern is one of $D$ (all distinct), $P_{12}$, $P_{13}$, $P_{23}$ (exactly the indicated two equal), or $A$ (all equal). In the coordinates of~\eqref{eq:hub3int} these are conditions of the form $q_i^\sigma=1$, $q_i^\rho=1$, $q_i^\sigma=q_i^\rho$, so~\eqref{eq:hub3int} splits over the $125$ patterns. Under the symmetries they form $14$ orbits: seven contain a factor of type $A$, and the other seven are listed with their sizes in Table~\ref{tab:hub3}.

\subsection{Orbit types}

\begin{lemma}\label{lem:types}
Let $T=\tau+\sigma+\rho$ have pattern $\pi$.
\begin{enumerate}
\item If $\pi=(D,D,D)$ or $(D,D,P_{12})$, then $T$ is equivalent to $\mathrm{GHZ}$ or $W$.
\item If $\pi=(D,P_{12},P_{12})$, then $T$ is equivalent to $\mathrm{GHZ}$, or it is biseparable in factor $1$, and the latter happens exactly when $\tau+\sigma$ and $\rho$ have the same zero in factor $1$.
\item If $\pi$ is $(P_{12},P_{12},P_{12})$ or $(P_{12},P_{12},P_{13})$, then $T$ is equivalent to $\mathrm{GHZ}$, except in the first case for $\tau+\sigma=0$.
\item If $\pi$ is $(D,P_{12},P_{13})$ or $(P_{12},P_{13},P_{23})$, then $T$ is equivalent to $\mathrm{GHZ}$ or $W$. (Proposition~\ref{prop:low} shows that only $\mathrm{GHZ}$ occurs in the first case and only $W$ in the second.)
\end{enumerate}
\end{lemma}

\begin{proof}
A sum of two rank-one tensors whose zeros differ in every factor is equivalent to $\mathrm{GHZ}$, by a $g\in\mathrm{GL}_2^3$ that sends the two terms to $s_1s_2s_3$ and $-u_1u_2u_3$.

(1) For $(D,D,D)$, suppose some flattening, say in factor $1$, has rank at most one, so that $T|_{x_1=r}=0$ for some $r\in\PP^1$. Writing $R_k=l_k\otimes R'_k$, we get $\sum_kl_k(r)R'_k=0$. If $r$ is the zero of $R_k$, the other two $R'_j$ are proportional, contradicting the pattern. Otherwise all coefficients are nonzero. Since the zeros avoid $\infty$, write $R'_k=\mu_k(1,t_k)\otimes(1,u_k)$ with $\mu_k\in\Cs$, and put $c_k=\mu_kl_k(r)\in\Cs$; then $c=(c_k)_k$ is orthogonal to $(1)_k$, $(t_k)$, $(u_k)$, and $(t_ku_k)$. As the $t_k$ are distinct, $c$ spans the orthogonal complement of $(1),(t)$, so $u_k=\alpha+\beta t_k$ with $\beta\ne0$, and then $0=\sum_kc_kt_ku_k=\beta\sum_kc_kt_k^2$; but $\sum_kc_kt_k^2\ne0$ by the Vandermonde determinant. So all flattenings have rank two, and $T$ is $\mathrm{GHZ}$ or $W$. For $(D,D,P_{12})$ write, in factor $3$, $\tau+\sigma=l\otimes M$, where $l$ is the common linear form of $\tau,\sigma$ in factor $3$ and $M\in\C^2\otimes\C^2$ (factors $1,2$) has rank two by Lemma~\ref{lem:2x2}(3), and $\rho=l_3\otimes w_3$ with $l_3$ a linear form in factor $3$ independent of $l$ and $w_3$ of rank one; so $T=l\otimes M+l_3\otimes w_3$. This flattening has rank two. If the flattening in factor $1$ had rank at most one, restricting at a point $r$ where it vanishes would give $l\otimes M|_{x_1=r}+l_3\otimes w_3|_{x_1=r}=0$, hence $M|_{x_1=r}=0$ as $l,l_3$ are independent, so $M$ would have rank at most one. Factor $2$ is the same.

(2) Let $l_2,l_3$ be the common linear forms of $\tau,\sigma$ in factors $2,3$, and $m_\tau,m_\sigma$ their forms in factor $1$. Then $R'=\tau+\sigma=(m_\tau+m_\sigma)\otimes l_2\otimes l_3$ is nonzero of rank one, and its zeros in factors $2$ and $3$ are those of $\tau$, which differ from those of $\rho$. So $T=R'+\rho$ is $\mathrm{GHZ}$ if the zeros also differ in factor $1$, and $l\otimes M$ with $M$ of rank two otherwise.

(3) For $(P_{12},P_{12},P_{12})$, $\tau+\sigma=(1+c)\tau$ with $c\in\Cs$, and $T=(1+c)\tau+\rho$, where $\tau$ and $\rho$ differ in every factor. For $(P_{12},P_{12},P_{13})$, $R'=\tau+\sigma$ has rank one, and its zero in factor $3$ is that of $m_\tau+m_\sigma$, where now $m_\tau,m_\sigma$ are the forms of $\tau,\sigma$ in factor $3$; it differs from the zeros of $\tau$ and $\sigma$, hence from that of $\rho$; so $R'$ and $\rho$ differ in every factor.

(4) For $(D,P_{12},P_{13})$, the argument of~(1) in factor $1$ shows that this flattening has rank two: now $R'_\tau,R'_\sigma$ share their row form $a$ and $R'_\tau,R'_\rho$ share their column form $b$, and writing $R'_\tau=\mu_\tau\,a\otimes b$, $R'_\sigma=\mu_\sigma\,a\otimes b_\sigma$, $R'_\rho=\mu_\rho\,a_\rho\otimes b$ with $\mu_k\in\Cs$, $a,a_\rho$ independent, and $b,b_\sigma$ independent, the relation $a\otimes(c_\tau b+c_\sigma b_\sigma)+c_\rho\,a_\rho\otimes b=0$ (with $c_k=\mu_kl_k(r)$) forces $c_\tau=c_\sigma=c_\rho=0$, whereas at most one $l_k(r)$ vanishes. In factor $2$ the flattening is $(\tau''+\sigma'')+\rho''$ with $\tau''+\sigma''$ of rank two, and factor $3$ is similar. So $T$ is $\mathrm{GHZ}$ or $W$. For $(P_{12},P_{13},P_{23})$: in factor $1$, $\tau+\sigma=l\otimes(\tau'+\sigma')$ and $\tau',\sigma'$ have different zeros in factors $2$ and $3$, so this has rank two; with $\rho$, the flattening in factor $1$ has rank two, and by symmetry all do. So $T$ is $\mathrm{GHZ}$ or $W$.
\end{proof}

\subsection{Models}
Let $\mathrm{Diag}\subseteq\mathrm{GL}_2^3$ be the diagonal subgroup. It acts on tensors through $\mathcal S$, and it is the stabilizer of the configuration $(0,\infty)$ in each factor. Since $\mathrm{GL}_2^3$ acts transitively on $\prod_i\Conf_2(\PP^1)$, we get
\[
\mathcal P=\{\text{triples of terms with zeros off }\{0,\infty\}\}/\mathrm{Diag}\cong\{(\text{triples of terms},\ b):\text{zeros off }b\}/\mathrm{GL}_2^3,
\]
where $b=(b_i,b'_i)_i$ is a configuration of boundary points. The bijection is the map from left to right, induced by the morphism that sends a triple to the triple together with $b_0=((0,\infty))_i$; its inverse sends the class of $(\text{triple},b)$ to the class of $g\cdot\text{triple}$, where $g$ moves $b$ to $b_0$ and can be chosen as a rational function of $b$, so both directions are constructible. Grouping by the orbit of $T$, the part of $\mathcal P$ where $T$ is equivalent to a normal form $\mathcal N$ is
\begin{equation}\label{eq:model}
\{(\text{ordered decompositions of $\mathcal N$ with the given pattern},\ b):\text{zeros off }b\}/\operatorname{Stab}(\mathcal N),
\end{equation}
where $\operatorname{Stab}(\mathcal N)$ is the stabilizer of $\mathcal N$ in $\mathrm{GL}_2^3$ modulo the scalars that act trivially. By Lemma~\ref{lem:boundary} and its proof, $\gamma$ is computed from $\mathcal N$ and $b$ by Lemma~\ref{lem:ghz},~\ref{lem:w}, or~\ref{lem:bisep}. In each case below $\operatorname{Stab}(\mathcal N)$ acts freely, and we give a gauge slice that meets every orbit once, except for a free action of $\mathbb Z/2$ in Proposition~\ref{prop:main}, which halves the integral. A constructible bijection preserves integrals of constructible functions, so each piece of~\eqref{eq:hub3int} becomes an integral over the slice, which is an arrangement as in Section~\ref{sec:models-to-arr}.

For $\mathrm{GHZ}$, $\operatorname{Stab}(\mathcal N)=T_S\rtimes\mathbb Z/2$, where $T_S=\{x_i\mapsto t_ix_i:t_1t_2t_3=1\}$ and $\mathbb Z/2$ is the simultaneous inversion $x_i\mapsto1/x_i$. Indeed, an element $g=(g_1,g_2,g_3)$ of the stabilizer maps the rank-one elements of the row space of $\mathcal N_{(1)}$, which are $s_2s_3$ and $u_2u_3$ by Lemma~\ref{lem:flat}, to themselves up to scale, and likewise in the other factors; so each $g_i$ preserves $\{0,\infty\}$, and since $g$ preserves $\mathcal N=s_1s_2s_3-u_1u_2u_3$ up to scale, either every $g_i$ is diagonal, with $t_1t_2t_3=1$, or every $g_i$ is antidiagonal. For $W$, $\operatorname{Stab}(\mathcal N)=\{x_i\mapsto\lambda x_i+c_i:\sum_ic_i=0\}$: by Lemma~\ref{lem:flat} in each factor, every $g_i$ fixes $\infty$, so $g_i(x)=\lambda_ix+c_i$, and $g$ maps $Z_W=\{x_1+x_2+x_3=0\}$ to itself only if $\lambda_1=\lambda_2=\lambda_3$ and $\sum_ic_i=0$.

\begin{proposition}[the main pieces]\label{prop:main}
\begin{enumerate}
\item The ordered decompositions of $\mathrm{GHZ}$ with pattern $(D,D,D)$ are the terms with zeros $z_{ki}=\alpha_iv_k$ in factor $i$, where $v\in(\Cs)^3$ has distinct entries and $\alpha_1\alpha_2\alpha_3v_1v_2v_3=1$, and coefficients proportional to $(v_2v_3(v_3-v_2),\,v_3v_1(v_1-v_3),\,v_1v_2(v_2-v_1))$.
\item The ordered decompositions of $W$ with pattern $(D,D,D)$ are the terms $\mu_k\prod_i(x_i-a_i-w_k)$ with $w$ distinct, $\sum_ia_i+\sum_kw_k=0$, and $\mu_k=1/\prod_{j\ne k}(w_k-w_j)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) No zero is special: if $z_{k3}=\infty$, then by Lemma~\ref{lem:slices} the restriction $\mathcal N|_{x_3=\infty}=s_1s_2$, of rank one, is a sum of the restrictions of the other two terms, which by Lemma~\ref{lem:2x2}(3) share a zero in factor $1$ or $2$, contradicting the pattern; the other cases are the same. So all zeros are in $\Cs$, and the restriction of $\mathcal N$ to $x_i=z_{ki}$ is $z_{ki}x_ax_b-1$. By Lemma~\ref{lem:2x2}(1) the other two terms $j,l$ satisfy $z_{ja}z_{lb}=z_{la}z_{jb}=1/z_{ki}$. The first equality says that $z_{ja}/z_{jb}=z_{la}/z_{lb}$, and letting $k$ vary shows that all three terms have the same ratios, so $z_{ki}=\alpha_iv_k$; the second equality then gives $\alpha_1\alpha_2\alpha_3v_1v_2v_3=1$. Conversely, these terms with these coefficients sum to a multiple of $x_1x_2x_3-1$, as one checks by expanding. (2) The same argument with Lemma~\ref{lem:2x2}(2): no zero is $\infty$, since $\mathcal N|_{x_i=\infty}$ has rank one, and $z_{ja}+z_{lb}=z_{la}+z_{jb}=-z_{ki}$ gives additive alignment and the sum condition. The coefficients are those for which the elementary symmetric functions of degrees two and three in the shifted variables cancel, by the Vandermonde identity.
\end{proof}

For~(1), $T_S$ acts simply transitively on $\alpha$ for fixed $v$, and the scaling $\alpha\mapsto\lambda\alpha$, $v\mapsto v/\lambda$ does not change the terms, so we may take $v_3=1$. We then apply the coordinate change $x_i\mapsto x_i/\alpha_i$, which is not in $\operatorname{Stab}(\mathcal N)$: it replaces the boundary points $b_i,b'_i$ by $b_i/\alpha_i,b'_i/\alpha_i$, the zeros by $\{1,v_1,v_2\}$ in every factor, and $Z_{\mathcal N}\cap(\Cs)^3$ by $\{x_1x_2x_3=1/(\alpha_1\alpha_2\alpha_3)\}=\{x_1x_2x_3=v_1v_2\}$. So a corner in $(\Cs)^3$ lies on $Z_{\mathcal N}$ when $x_1x_2x_3=v_1v_2$. The inversion acts freely on the $T_S$-orbits of decompositions: any element $x_i\mapsto t_i/x_i$ of $T_S\cdot\iota$ fixing a decomposition up to rescaling $v$ would satisfy $t_i/v_k=\lambda v_k$, hence $v_k^2=t_i/\lambda$, impossible for three distinct $v_1,v_2,v_3$. For~(2), the shifts act simply transitively on $a$ and the scaling on $w$, so we take $w=(0,1,\omega)$, with $\omega\ne0,1$. Applying the coordinate change $x_i\mapsto x_i-a_i$ replaces the boundary points $b_i,b'_i$ by $b_i-a_i,b'_i-a_i$, the zeros by $\{0,1,\omega\}$ in every factor, and $Z_{\mathcal N}\cap\C^3$ by $\{x_1+x_2+x_3=-\sum_ia_i\}=\{x_1+x_2+x_3=1+\omega\}$. So a finite corner lies on $Z_{\mathcal N}$ when its coordinates sum to $1+\omega$.

\begin{proposition}[pattern $(D,D,P_{12})$]\label{prop:classa}
Order the factors so that $\tau$ and $\sigma$ share their zero in factor $1$, so the pattern is $(P_{12},D,D)$.
\begin{enumerate}
\item If $T$ is equivalent to $\mathrm{GHZ}$, then up to $\operatorname{Stab}(\mathcal N)$ there is a unique $r\in\Cs\setminus\{1\}$ such that the zeros are $\{\infty,1\}$ in factor $1$ (with $\infty$ shared by $\tau$ and $\sigma$), $\{0,1,1/r\}$ in factor $2$, and $\{0,1,r\}$ in factor $3$, and $\operatorname{Stab}(\mathcal N)$ acts freely.
\item If $T$ is equivalent to $W$, then up to $\operatorname{Stab}(\mathcal N)$ the zeros are $\{\infty,1\}$ in factor $1$ and $\{0,-1,\infty\}$ in factors $2$ and $3$, and $\operatorname{Stab}(\mathcal N)$ acts freely and transitively on these decompositions.
\end{enumerate}
\end{proposition}

\begin{proof}
$\mathcal N-\rho=\tau+\sigma=l\otimes M$ has a flattening of rank one in factor $1$, so by Lemma~\ref{lem:flat}, $\rho=(s_1+\lambda u_1)s_2s_3$ up to the inversion (or $\rho=(s_1+\kappa u_1)u_2u_3$ for $W$), with $\lambda\ne0$ because $\tau$ and $\sigma$ are not proportional. For $\mathrm{GHZ}$, $\tau+\sigma=-u_1\otimes(u_2u_3+\lambda s_2s_3)$, and Lemma~\ref{lem:2x2}(1) parametrizes the decompositions of the $2\times2$ part by $(p_1,r_1)$; the zeros of $\tau,\sigma$ in factors $2,3$ are not $0$, which is the zero of $\rho$ there, and not $\infty$: the restriction of $\mathcal N$ to $\{x_2=\infty\}$ is $s_1s_3$, of rank one, so if $\tau$ had the zero $\infty$ in factor $2$, then by Lemmas~\ref{lem:slices} and~\ref{lem:2x2}(3) $\sigma$ and $\rho$, whose restrictions are nonzero, would share a zero in factor $1$ or $3$, contradicting the pattern; the other cases are the same. The torus $T_S$ acts simply transitively on $(\lambda,p_1)$, which we fix to $\lambda=-1$, $p_1=1$, leaving $r=r_1\ne1$. The inversion exchanges the two choices for $\rho$, so no factor $1/2$ arises. For $W$, $\tau+\sigma=u_1\otimes(s_2u_3+u_2s_3-\kappa u_2u_3)$, decomposed by Lemma~\ref{lem:2x2}(2) with parameters $(p_1,r_1)$; no zero of $\tau,\sigma$ in factors $2,3$ is $\infty$, because $\infty$ is the zero of $\rho$ there. The shifts and the scaling act simply transitively on $(\kappa,p_1,r_1)$.
\end{proof}

\begin{proposition}[the remaining patterns]\label{prop:low}
\begin{enumerate}
\item $(D,P_{12},P_{12})$, $\mathrm{GHZ}$: up to $T_S$, $\tau+\sigma=s_1s_2s_3$ and $\rho=-u_1u_2u_3$; the zeros of $\tau,\sigma$ in factor $1$ are $1$ and a parameter $z\in\Cs\setminus\{1\}$, and the residual torus $x_2\mapsto tx_2$, $x_3\mapsto x_3/t$ acts freely on the boundary points of factor $2$, which we gauge by setting one of them to $1$.
\item $(D,P_{12},P_{12})$, biseparable: $T$ is equivalent to $s_1\otimes(s_2s_3-u_2u_3)$, $\gamma=2-k$ where $k$ is the number of pairs of boundary points $(b_2,b_3)$ in factors $2,3$ with $b_2b_3=1$, and this piece equals
\[
2\int_{b_2\in\Cs\setminus\{1\},\ (b_3,b'_3)\in\Conf_2(\Cs)}(2-k)^d\,d\chi,\qquad k=\#\{(x,y)\in\{1,b_2\}\times\{b_3,b'_3\}:xy=1\}.
\]
\item $(P_{12},P_{12},P_{13})$, $\mathrm{GHZ}$: the zeros are $\{0,\infty\}$ in factors $1$ and $2$ and $\{\infty,1\}$ in factor $3$, with one boundary point of factor $1$ at $1$.
\item $(D,P_{12},P_{13})$, $\mathrm{GHZ}$: the zeros are $\{1,\infty,0\}$ for $(\tau,\sigma,\rho)$ in factor $1$, $\{\infty,1\}$ for $(\tau{=}\sigma,\rho)$ in factor $2$, and $\{0,1\}$ for $(\tau{=}\rho,\sigma)$ in factor $3$, with no parameter and no residual stabilizer; $W$ does not occur.
\item $(P_{12},P_{13},P_{23})$: $\mathrm{GHZ}$ does not occur; for $W$ the zeros are $\{\infty,0\}$ in every factor ($\infty$ shared by two terms), with one boundary point of factor $1$ at $1$, and $\gamma=5-C$.
\item $(P_{12},P_{12},P_{12})$: this piece equals $-\Lambda_2$, where $\Lambda_2=\{2{:}\,2,\,3{:}\,{-16},\,4{:}\,56,\,5{:}\,{-80},\,6{:}\,38\}$ is the law of $\gamma(\one+\rho)$ over the $\rho\in\mathcal S$ whose zeros differ from those of $\one$ in every factor.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{lem:types}(2), $R'=\tau+\sigma$ and $\rho$ are rank one with distinct zeros in every factor, so $g$ sends them to $s_1s_2s_3$ and $-u_1u_2u_3$, uniquely up to $T_S$ (the inversion would exchange $R'$ and $\rho$). Then $\tau=(as_1+bu_1)s_2s_3$ and $\sigma=((1-a)s_1-bu_1)s_2s_3$ with $b\ne0$ and $a\ne0,1$, so that the two zeros are distinct points of $\Cs$, and every ordered pair of distinct points of $\Cs$ occurs once. The factor $t_1$ of $T_S$ moves the zero of $\tau$ to $1$, and the remaining torus acts on factor $2$, where both boundary points are in $\Cs$ because $0$ and $\infty$ are zeros.

(2) Here $T=l\otimes M$, with $l$ the common zero of $R'$ and $\rho$ in factor $1$ and $M$ of rank two, so $T$ is equivalent to $s_1\otimes(s_2s_3-u_2u_3)$. The boundary of factor $1$ avoids the zero of $\rho$, which is the zero of $l$, so by Lemma~\ref{lem:bisep}, $\gamma=\gamma(M)$, and the boundary formula for $2\times2$ matrices gives $\gamma(M)=-\chi(Z_M\setminus B)=-(2-4+k)$. The stabilizer of $s_1\otimes M$ is the group of M\"obius maps of factor $1$ fixing $0$, which acts simply transitively on the ordered pair of zeros of $\tau,\sigma$, times the stabilizer of $M$ in factors $2,3$. The latter moves the ordered decomposition of $M$ to $(s_2s_3,-u_2u_3)$, with residual torus $x_2\mapsto tx_2$, $x_3\mapsto x_3/t$, which we fix by putting one boundary point of factor $2$ at $1$. The boundary of factor $1$ then ranges over $\Conf_2(\PP^1\setminus\{0,1,\infty\})$, of Euler characteristic $2$.

(3) As in~(1), $R'=s_1s_2s_3$ and $\rho=-u_1u_2u_3$ up to $T_S$. Then $\tau$ shares the zero $\infty$ of $\rho$ in factor $3$, so $\tau=\kappa s_1s_2u_3$ and $\sigma=s_1s_2(s_3-\kappa u_3)$ with $\kappa\in\Cs$. The factor $t_3$ fixes $\kappa=1$, and the remaining torus acts freely on the boundary points of factor $1$, which are in $\Cs$.

(4) $\mathcal N-\rho=\tau+\sigma$ has a flattening of rank one in factor $2$, so by Lemma~\ref{lem:flat} the zeros of $\rho$ in factors $1$ and $3$ are both $0$ or both $\infty$; similarly $\mathcal N-\sigma=\tau+\rho$ puts the zeros of $\sigma$ in factors $1$ and $2$ at $(0,0)$ or $(\infty,\infty)$. As the zeros of $\rho$ and $\sigma$ in factor $1$ differ, up to the inversion $\rho$ has zeros $0$ and $\sigma$ has zeros $\infty$. For $W$, Lemma~\ref{lem:flat} would put both at $\infty$, so $W$ is excluded. Write $\rho=\kappa s_1(s_2-ru_2)s_3$. Since $\tau$ and $\sigma$ share the zero $\infty$ in factor $2$, $\mathcal N-\rho$ is divisible by $u_2$, which forces $\kappa=1$, and $\mathcal N-\rho=u_2(rs_1s_3-u_1u_3)$ with $r\ne0$ (if $r=0$ it would have rank one, contradicting the pattern). Since we already showed that $\sigma$ has zeros $(\infty,\infty)$ in factors $1$ and $2$, $\sigma$ is divisible by $u_1$, while $\tau$ is divisible by $s_3$; splitting $rs_1s_3-u_1u_3$ accordingly gives $\tau=u_2(rs_1+au_1)s_3$ and $\sigma=-u_1u_2(u_3+as_3)$ with $a\ne0$. The torus $T_S$ acts simply transitively on $(r,a)$, and $r=1$, $a=-1$ gives the stated zeros.

(5) Each pair of terms shares a zero, so Lemma~\ref{lem:flat} applies three times. For $\mathrm{GHZ}$ it puts all six zeros involved at the same special point, say $0$; then every term contains at least two of the forms $s_1,s_2,s_3$ and vanishes at $(0,0,0)$, where $\mathcal N=-u_1u_2u_3\ne0$, a contradiction. For $W$ it puts them at $\infty$: $\tau=\mu_\tau u_1u_2(s_3-au_3)$, $\sigma=\mu_\sigma u_1(s_2-bu_2)u_3$, $\rho=\mu_\rho(s_1-cu_1)u_2u_3$, and comparing with $\mathcal N$ gives $\mu_\tau=\mu_\sigma=\mu_\rho=1$ and $a+b+c=0$. The shifts act simply transitively on $(a,b,c)$, and the scaling acts freely on the boundary points of factor $1$, which avoid $0$ and $\infty$. As no boundary point is at $\infty$, $P=L=0$.

(6) $\tau+\sigma=(1+c)\tau$. For $c\in\Cs\setminus\{-1\}$, Hadamard division by $(1+c)\tau$ gives $T\sim\one+\rho/(1+c)$, whose law is $\Lambda_2$, and $\chi(\Cs\setminus\{-1\})=-1$. For $c=-1$, $T=\rho$ does not depend on $c$ and the free variable $\rho$ contributes $0$. The law $\Lambda_2$ is computed by the model of a two-term decomposition: up to $T_S$ the terms are $s_1s_2s_3$ and $-u_1u_2u_3$, the boundary avoids $\{0,\infty\}$, so $P=L=0$ and $\gamma=6-C$; fixing one boundary point in factors $1$ and $2$ at $1$ leaves a central toric arrangement in $(\Cs)^4$.
\end{proof}

\subsection{Patterns with a factor of type \texorpdfstring{$A$}{A}}

\begin{proposition}\label{prop:A}
The patterns with a factor of type $A$ contribute $54\cdot2^d-107$ to~\eqref{eq:hub3int}.
\end{proposition}

\begin{proof}
Let $U_i$ be the locus where factor $i$ has type $A$, that is, $q_i^\sigma=q_i^\rho=1$. On $U_1$, $T=(1,1)\otimes M$ with $M=\one+\sigma'+\rho'$ a sum of three points of the Segre torus of $2\times2$ matrices, and the zero $-1$ of $(1,1)$ is not $0$ or $\infty$, so $\gamma(T)=\gamma(M)$ by Lemma~\ref{lem:bisep} if $M\ne0$; if $M=0$, then $T=0$ and $\gamma(T)=0=\gamma(M)$. The remaining coordinates $(c,q_2,q_3)$ of $\sigma$ and $\rho$ form the torus $\Phi'_H\cong(\Cs)^6$ of the four-cycle $C(2,3,2,d)$ with vertices of sizes $2,3,2,d$ sliced at the vertex of size $d$, whose marginal is $M$, so by Theorem~\ref{thm:slice}, $\int_{U_1}\gamma^d\,d\chi=\mldeg C(2,3,2,d)$ for $d\ge1$. The function $\gamma(M)$ of a $2\times2$ matrix takes only the values $0,1,2$, so this integral is $\omega(1)+\omega(2)2^d$ with $\omega(0)+\omega(1)+\omega(2)=0$. At $d=1$ it is $1$, because the four-cycle with a vertex of size $1$ is a path, and at $d=2$ it is $\mldeg C(2,2,3,2)=37$~\cite[Table~1]{SivarajanSP}. Hence $\omega=\{0{:}\,17,\,1{:}\,{-35},\,2{:}\,18\}$ and $\int_{U_1}\gamma^d\,d\chi=18\cdot2^d-35$. On $U_1\cap U_2$, $T=(1,1)\otimes(1,1)\otimes m$ with $m=(1+c+c',1+cq_3+c'q'_3)$, and $\gamma(T)$ is $1$ if both entries of $m$ are nonzero and $0$ otherwise (Lemma~\ref{lem:bisep} twice). For fixed $(c,c')$ the set $\{1+cq_3+c'q'_3\ne0\}\subseteq(\Cs)^2$ has Euler characteristic $1$, and $\chi\{(c,c')\in(\Cs)^2:1+c+c'\ne0\}=1$; so the law is $\{1{:}\,1,\,0{:}\,{-1}\}$. On $U_1\cap U_2\cap U_3$, $T=(1+c+c')(1,1)^{\otimes3}$, with the same law. By inclusion--exclusion the union contributes $3(18\cdot2^d-35)-3+1$.
\end{proof}

\subsection{Assembly}
Table~\ref{tab:hub3} lists the laws of the pieces, each obtained from the models of Propositions~\ref{prop:main}--\ref{prop:low} by Propositions~\ref{prop:toric} and~\ref{prop:affine}, together with Proposition~\ref{prop:A}. Summing with the orbit sizes gives
\[
\omega=\{0{:}\,{-103},\,1{:}\,2965,\,2{:}\,{-4296},\,3{:}\,{-19704},\,4{:}\,57408,\,5{:}\,{-52728},\,6{:}\,16458\},
\]
which proves Theorem~\ref{thm:hub3}. As a check, the law of each pattern sums to $0$, as it must because $\Cs$ acts freely on each stratum by scaling one term, except for the two main pieces, whose sums $8$ and $-8$ cancel.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lcl@{}}
\toprule
pattern, type & orbit & law $\{g:\chi\}$ of one pattern\\
\midrule
$(D,D,D)$, $\mathrm{GHZ}$ & $1$ & $\{0{:}\,8,\,1{:}\,2016,\,2{:}\,{-7872},\,3{:}\,{-9216},\,4{:}\,65832,\,5{:}\,{-83712},\,6{:}\,32952\}$\\
$(D,D,D)$, $W$ & $1$ & $\{0{:}\,{-128},\,1{:}\,1344,\,2{:}\,2400,\,3{:}\,{-20208},\,4{:}\,29328,\,5{:}\,{-12744}\}$\\
$(D,D,P_{12})$ & $9$ & $\{1{:}\,{-48},\,2{:}\,144,\,3{:}\,1504,\,4{:}\,{-5984},\,5{:}\,7192,\,6{:}\,{-2808}\}$\\
$(D,P_{12},P_{12})$ & $9$ & $\{0{:}\,{-4},\,1{:}\,16,\,3{:}\,{-104},\,4{:}\,368,\,5{:}\,{-504},\,6{:}\,228\}$\\
$(P_{12},P_{12},P_{13})$ & $18$ & $\{2{:}\,{-4},\,3{:}\,36,\,4{:}\,{-128},\,5{:}\,172,\,6{:}\,{-76}\}$\\
$(D,P_{12},P_{13})$ & $18$ & $\{2{:}\,{-16},\,3{:}\,{-152},\,4{:}\,784,\,5{:}\,{-1072},\,6{:}\,456\}$\\
$(P_{12},P_{13},P_{23})$ & $6$ & $\{2{:}\,32,\,3{:}\,{-140},\,4{:}\,192,\,5{:}\,{-84}\}$\\
$(P_{12},P_{12},P_{12})$ & $3$ & $\{2{:}\,{-2},\,3{:}\,16,\,4{:}\,{-56},\,5{:}\,80,\,6{:}\,{-38}\}$\\
type $A$ in some factor & $61$ patterns & $\{0{:}\,53,\,1{:}\,{-107},\,2{:}\,54\}$ in total\\
\bottomrule
\end{tabular}
\caption{The pieces of~\eqref{eq:hub3int}. The first row already includes the factor $1/2$ of Proposition~\ref{prop:main}.}\label{tab:hub3}
\end{table}

\begin{remark}
As independent checks, not used in the proof, the models of Propositions~\ref{prop:classa} and~\ref{prop:low}(1)--(5) have the same numbers of points over $\mathbb F_p$, for $p=7$ and $p=11$, as the corresponding strata of $\mathcal S^2$, value by value of $\gamma$; the laws of twelve of the fourteen orbits, all except the two largest, $(D,D,D)$ and $(D,D,P_{12})$, agree with polynomial fits of point counts for $7\le p\le31$; and Lemmas~\ref{lem:ghz} and~\ref{lem:w} agree with a direct computation of $\gamma$ on several thousand random tensors.
\end{remark}

\section{\texorpdfstring{$K_4$}{K4}}\label{sec:k4}

Let $G=K_4$ with vertex $v$ of size $X$ and the other three vertices $u_1,u_2,u_3$ of sizes $e,2,2$. We slice at $v$, so $H$ is the triangle on $u_1,u_2,u_3$ and $n=3$.

\subsection{Reduction to translates of a conic}
In corner coordinates the free coordinates of $\Phi'_H$ are $\alpha_i=\theta_{u_1u_2}(i,1)$ and $\beta_i=\theta_{u_1u_3}(i,1)$ for $i=1,\dots,e-1$, and $c=\theta_{u_2u_3}(1,1)$, so $\dim\Phi'_H=2e-1$. Put $\alpha_0=\beta_0=1$ and
\[
C=\{1+x+y+cxy=0\}\subseteq(\Cs)^2,\qquad g_i=(\alpha_i^{-1},\beta_i^{-1}),\qquad C_i=g_iC\quad(i=0,\dots,e-1).
\]
The map $(\alpha_i,\beta_i)_i\mapsto(g_i)_i$ is an automorphism of $(\Cs)^{2(e-1)}$, so we use $(c,g_1,\dots,g_{e-1})$ as coordinates on $\Phi'_H$.

\begin{lemma}\label{lem:k4gamma}
For $\varphi=(c,g_1,\dots,g_{e-1})$, $\gamma(T(\varphi))=\chi\bigl((\Cs)^2\setminus(C_0\cup\dots\cup C_{e-1})\bigr)$.
\end{lemma}

\begin{proof}
Write $y^2=(1,x)$, $y^3=(1,y)$ on $\Tor_2\times\Tor_2=(\Cs)^2$. Then $T(\varphi)(y^1,y^2,y^3)=\sum_iy^1_i\,\ell_i(x,y)$ with $\ell_i=1+\alpha_ix+\beta_iy+c\alpha_i\beta_ixy$, and $\{\ell_i=0\}=C_i$. Fix $(x,y)$ and let $S=\{i:\ell_i(x,y)\ne0\}$. If $S\ne\{0,\dots,e-1\}$, then scaling a coordinate $y^1_i$ with $i\notin S$ is a free $\Cs$-action on $\{y^1\in\Tor_e:\sum_iy^1_i\ell_i\ne0\}$ (for $e=1$ this set is empty), so this fiber has $\chi=0$. If $S$ is everything, the fiber is the complement in $\PP^{e-1}$ of $e+1$ hyperplanes in general position, with $\chi=(-1)^{e-1}$ by Lemma~\ref{lem:arr}, since $\beta(U_{e,e+1})=1$. Hence $\Gamma(T)=(-1)^{e-1}\chi((\Cs)^2\setminus\bigcup_iC_i)$, and $\gamma=(-1)^{(e-1)+2}\Gamma$.
\end{proof}

So, by Theorem~\ref{thm:slice} and~\eqref{eq:weights},
\begin{equation}\label{eq:k4}
\mldeg K_4(X;e,2,2)=-\sum_s\omega_e(s)\,s^X,\qquad \omega_e(s)=\chi\bigl\{(c,g_1,\dots,g_{e-1})\in(\Cs)^{2e-1}:\gamma=s\bigr\}.
\end{equation}

If $c=1$ then $C=\{x=-1\}\cup\{y=-1\}$, and $\bigcup_iC_i$ is a union of $k_a$ vertical and $k_b$ horizontal lines, where $k_a$ and $k_b$ are the numbers of distinct first and second coordinates among the $g_i$. Then $\gamma=k_ak_b$.

Now let $c\ne1$. Then $1+x+y+cxy=(1+x)(1+y)+(c-1)xy$ is irreducible, and $y=-(1+x)/(1+cx)$ identifies $C$ with $\PP^1\setminus\{0,\infty,-1,-1/c\}$, so $\chi(C)=-2$. Let $k$ be the number of distinct curves among the $C_i$; since the stabilizer of $C$ in $(\Cs)^2$ is trivial (shown below), it is the number of distinct $g_i$. For distinct curves $C_i\ne C_j$ let $\nu_{ij}$ be the number of points of $C_i\cap C_j$ (counted without multiplicity), and let $t$ be the number of points lying on three distinct curves. Then by inclusion--exclusion for $\chi$ of the union and $\chi((\Cs)^2)=0$,
\begin{equation}\label{eq:k4ie}
\gamma=2k+\sum_{i<j}\nu_{ij}-t\qquad(e\le3),
\end{equation}
the sum running over pairs of distinct curves. For $e=2$ the term $t$ is absent.

\subsection{Pairs of translates}
Let $c\ne0,1$. For $h=(a,b)\ne1$, the point $(x,y)\in C$ lies on $hC$ if and only if $(x/a,y/b)\in C$. Eliminating $y$ shows that the $x$-coordinates of $C\cap hC$ are the roots of
\[
Q_h(x)=c(1-b)x^2+\bigl(c+a-b(ac+1)\bigr)x+a(1-b),
\]
which vanishes identically only for $h=1$. Hence the stabilizer of $C$ in $(\Cs)^2$ is trivial and two distinct translates meet in at most two points. Let $B=\{a=1\}\cup\{b=1\}\setminus\{1\}$, so $\chi(B)=-2$.

\begin{lemma}\label{lem:pairtypes}
Let $c\ne0,1$ and $h\ne1$.
\begin{enumerate}
\item If $h\in B$ then $C\cap hC=\emptyset$ (type $B$).
\item If $h\notin B$, then $C\cap hC$ has one point (type $T$) or two points (type $G$). Type $T$ holds if and only if $h=P/\iota(P)=c\,(x^2,y^2)$ for a point $P=(x,y)\in C$ with $cx^2\ne1$, where $\iota(x,y)=(1/(cx),1/(cy))$ is an involution of $C$. Then $P$ is the unique point of $C\cap hC$, $hC$ is tangent to $C$ at $P$, and $P\mapsto h$ is injective.
\item The set $D_c$ of $h$ of type $T$ is the bijective image of $\PP^1\setminus\{0,\infty,-1,-1/c,\pm c^{-1/2}\}$ under an injective morphism, so $\chi(D_c)=-4$; it is disjoint from $B$; and the set of $h$ of type $G$ has $\chi=-1+2+4=5$.
\item The type of $h^{-1}$ equals the type of $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $b=1$, $Q_h=(a-1)(1-c)x$, and for $a=1$, $Q_h=(1-b)(x+1)(cx+1)$. In both cases the roots (with $x=\infty$ when the degree drops) lie in $\{0,\infty,-1,-1/c\}$, the boundary points of $C$, so no point of $(\Cs)^2$ lies on both curves.
(2) For $h\notin B$ the leading and constant coefficients of $Q_h$ are nonzero, and $Q_h(-1)=b(a-1)(c-1)$ and $Q_h(-1/c)=(a-1)(c-1)/c$ are nonzero, so both roots give torus points and $\#(C\cap hC)\in\{1,2\}$. A double root is a point $P$ where $C$ and $hC$ are tangent. The logarithmic Gauss map of $C$, $x\mapsto d\log y/d\log x=(1-c)x/\bigl((1+x)(1+cx)\bigr)$, has degree two with deck involution $\iota$: substituting $x\mapsto1/(cx)$ gives $(1-c)\,\frac{1}{cx}\big/\bigl((1+\frac1{cx})(1+\frac1x)\bigr)=(1-c)x/\bigl((1+cx)(1+x)\bigr)$, and the $y$-coordinate of the point over $1/(cx)$ is $1/(cy)$. Two translates $C$ and $hC$ are tangent at $P\in C$ if and only if $h^{-1}P\in C$ has the same logarithmic tangent as $P$, i.e.\ $h^{-1}P=\iota(P)$, so $h=P/\iota(P)=c(x^2,y^2)$; it is $\ne1$ if and only if $P$ is not a fixed point of $\iota$, i.e.\ $cx^2\ne1$. Since $h$ determines the tangency point $P$, the map is injective.
(3) By (2), $P\mapsto P/\iota(P)$ maps $C\setminus\{cx^2=1\}$ bijectively onto $D_c$, and $D_c\cap B=\emptyset$ since $C\cap hC\ne\emptyset$ for $h\in D_c$. Then $\chi(\{h\notin B\cup\{1\}\})=\chi((\Cs)^2)-1-\chi(B)=1$, so type $G$ has $\chi=1-(-4)=5$. (4) $h^{-1}C\cap C=h^{-1}(C\cap hC)$.
\end{proof}

\begin{theorem}\label{thm:k4binary}
For every $X\ge1$,
\[
\mldeg K_4(X;2,2,2)=5\cdot6^X-4\cdot5^X-3\cdot4^X+3\cdot2^X-1.
\]
\end{theorem}

\begin{proof}
Here $e=2$ and $\varphi=(c,g_1)\in(\Cs)^3$. For $c=1$, each coordinate of $g_1$ equals $1$ (one value, $\chi=1$) or not ($\chi=-1$), so $\gamma=k_ak_b$ contributes $\{1{:}\,1,\,2{:}\,{-2},\,4{:}\,1\}$. For $c\ne1$ ($\chi=-1$), $g_1=1$ gives $\gamma=2$, and otherwise $\gamma=4+\#(C\cap g_1C)$, which is $4,5,6$ on types $B,T,G$, of Euler characteristics $-2,-4,5$. Altogether $\omega_2=\{1{:}\,1,\,2{:}\,{-3},\,4{:}\,3,\,5{:}\,4,\,6{:}\,{-5}\}$, and~\eqref{eq:k4} gives the formula.
\end{proof}

The values for $X=1,2,3,4$ are $3$, $43$, $411$, $3259$. The case $X=1$ is the binary triangle.

\subsection{Three translates}

\begin{theorem}\label{thm:k4}
For every $X\ge1$,
\[
\begin{aligned}
\mldeg K_4(X;3,2,2)={}&260\cdot12^X-468\cdot11^X+84\cdot10^X+160\cdot9^X-18\cdot8^X-24\cdot7^X\\
&+31\cdot6^X-12\cdot5^X-15\cdot4^X-4\cdot3^X+7\cdot2^X-1.
\end{aligned}
\]
\end{theorem}

The values for $X=1,\dots,5$ are $7$, $411$, $13747$, $326403$, $6366547$. For $X=1$ the vertex $v$ can be deleted, leaving the triangle with sizes $(3,2,2)$, whose ML degree $7$ is in~\cite{SivarajanSP}; for $X=2$, relabeling gives $K_4(2;3,2,2)=K_4(3;2,2,2)$, which is $411$ by Theorem~\ref{thm:k4binary}. Neither value is used in the proof.

The rest of this section proves Theorem~\ref{thm:k4}. Here $\varphi=(c,g_1,g_2)\in(\Cs)^5$, and we compute $\omega_3$.

\emph{The case $c=1$.} For one coordinate, the number of distinct values among $1,a_1,a_2$ is $1,2,3$ on sets of Euler characteristic $1,-3,2$. So $\gamma=k_ak_b$ contributes $\{1{:}\,1,\,2{:}\,{-6},\,3{:}\,4,\,4{:}\,9,\,6{:}\,{-12},\,9{:}\,4\}$.

\emph{The case $c\ne1$, $k\le2$.} The base $c\in\Cs\setminus\{1\}$ has $\chi=-1$. For $k=1$, $\gamma=2$ with $\chi=-1$. For $k=2$ there are three ways for two of $1,g_1,g_2$ to coincide, each giving the relative position $h\ne1$ freely, and $\gamma=4+\#(C\cap hC)$. By Lemma~\ref{lem:pairtypes} this contributes $\{4{:}\,6,\,5{:}\,12,\,6{:}\,{-15}\}$.

\emph{The case $c\ne1$, $k=3$.} Now $g_1,g_2\ne1$ and $g_1\ne g_2$, and the relative positions are $h_{01}=g_1$, $h_{02}=g_2$, $h_{12}=g_2/g_1$. The maps $(g_1,g_2)\mapsto(g_1^{-1},g_2g_1^{-1})$ (translating by $g_1^{-1}$ and relabeling) and $(g_1,g_2)\mapsto(g_2,g_1)$ act fiberwise over $c$, permute the three relative positions by all of $S_3$ up to inversion, and preserve $\gamma$ and $t$. By Lemma~\ref{lem:pairtypes}(4) the Euler characteristic of the set where $(h_{01},h_{02},h_{12})$ have given types depends only on the multiset of types. For types $\tau_1,\tau_2,\tau_3\in\{B,T,G\}$ we write $[\tau_1\tau_2\tau_3]_c$ for the fiber Euler characteristic over $c$ of the set where $(h_{01},h_{02},h_{12})$ have types $(\tau_1,\tau_2,\tau_3)$, and $\tau_1\tau_2\tau_3$ (e.g.\ $BTG$) for the total over all $c\ne0,1$ and all orderings, split by $t$ when needed. By the symmetry, $[\tau_1\tau_2\tau_3]_c$ is invariant under permuting the $\tau_i$, fiber by fiber. By~\eqref{eq:k4ie}, $\gamma=6+\#\{T\text{-pairs}\}+2\,\#\{G\text{-pairs}\}-t$. A pair of type $B$ meets nowhere, so strata containing a $B$ have $t=0$; and $t\le1$ always. Indeed, $P\in g_iC$ if and only if $g_i\in PC^{-1}$, and $C^{-1}=(c,c)\cdot C$ is a translate of $C$. If two distinct points $P,P'$ lay on all three curves, then $1,g_1,g_2$ would be three distinct points of $PC^{-1}\cap P'C^{-1}$, contradicting that two distinct translates of $C$ (the stabilizer is trivial) meet in at most two points.

\begin{lemma}\label{lem:k4strata}
The strata of the $k=3$ locus over $c\ne0,1$ have the following Euler characteristics:
{\small\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{lcccccccccccc}
\text{stratum}&BBB&BBT&BTT&BBG&BTG&BGG&TTT_0&TTG_0&TGG_1&TGG_0&GGG_1&GGG_0\\
\gamma&6&7&8&8&9&10&9&10&10&11&11&12\\
\chi&-4&24&48&-30&-192&156&28&-192&-48&396&72&-260
\end{array}
\]}
where a subscript records $t$, and the strata $TTT_1$ and $TTG_1$ are empty.
\end{lemma}

\begin{proof}
Over $c$, $\chi(\Cs\setminus\{1\})=-1$ and $\chi(\Cs\setminus\{\pm1\})=-2$.

$BBB$: $g_1,g_2\in B$ with $g_2/g_1\in B$ forces $g_1,g_2$ to lie on the same line $\{a=1\}$ or $\{b=1\}$, so $[BBB]_c=2\cdot(-1)(-2)=4$ and $BBB=-4$.

$BBT$: $g_1=(1,b)$, $g_2=(a,1)$ (or the mirror) with $g_2/g_1=(a,1/b)\in D_c$, and $D_c\cap B=\emptyset$; so $[BBT]_c=2\chi(D_c)=-8$ and $BBT=3\cdot(-8)(-1)=24$.

$BTT$: $g_1=(1,b)$ and $g_2=P/\iota(P)$, $g_2/g_1=P'/\iota(P')$ give $x'^2=x^2$; $x'=x$ would force $b=1$, so $x'=-x$, and then $b\ne1$ holds automatically. The parameter $x$ ranges over $\PP^1$ minus $\{0,\infty,\pm1,\pm1/c,\pm c^{-1/2}\}$, which is $8$ points, or $6$ when $c=-1$. With the mirror, $[BTT]_c=-12$, or $-8$ at $c=-1$, so $BTT=3\bigl((-12)(-2)-8\bigr)=48$.

$BBG$: $[BB{*}]_c=\chi(B)(\chi(B)-1)=6$, so $[BBG]_c=6-4+8=10$ and $BBG=-30$.

$BTG$: $[BT{*}]_c=\chi(B)\chi(D_c)=8$, so $[BTG]_c=8-[BTB]_c-[BTT]_c=8+8+12=28$ (with $[BTB]_c=[BBT]_c$), or $24$ at $c=-1$, and $BTG=6\bigl(28\cdot(-2)+24\bigr)=-192$.

$BGG$: $[B{*}{*}]_c=\chi(B)\cdot\chi((\Cs)^2\setminus\{1,g_1\})=4$, so, using $[BB{*}]_c=6$, $[BT{*}]_c=8$, $[BGB]_c=[BBG]_c=10$ and $[BGT]_c=[BTG]_c=28$, we get $[BGG]_c=4-6-8-10-28=-48$, or $-44$ at $c=-1$, and $BGG=3\bigl((-48)(-2)-44\bigr)=156$.

$t=1$: a pair of type $T$ meets only at its tangency point, so a triple point of a configuration containing a $T$-pair is that point. Given a curve $g_iC$ and a point $P$ on it, at most one other translate is tangent to $g_iC$ at $P$: translating by $g_i^{-1}$ and applying Lemma~\ref{lem:pairtypes}(2), it is $g_i\,(P'/\iota(P'))\,C$ with $P'=g_i^{-1}P$. Since any two of the three pairs share a curve, two $T$-pairs with the same tangency point would force two of the curves to coincide; hence $TTT_1=TTG_1=\emptyset$. Likewise, in $TGG_1$, say $C_0,C_1$ are tangent at $P$ and $P\in C_2$; then $C_2$ is not tangent to $C_0$ or $C_1$ at $P$. A pair meeting at a point without tangency has a simple root of $Q_h$ there, hence a second intersection point, so both other pairs have type $G$ automatically. Writing $P\in C_2$ as $Q:=g_2^{-1}P\in C$, the stratum is $\{(c,P,Q)\}$ with $P$ in the parameter space of $D_c$, $Q\in C\setminus\{P,\iota(P)\}$ ($Q=P$ means $g_2=1$, and $Q=\iota(P)$ means $g_2=g_1$), $g_1=P/\iota(P)$, $g_2=P/Q$, with fiber Euler characteristic $(-4)(-4)=16$; hence $TGG_1=3\cdot16\cdot(-1)=-48$. The incidence $I=\{(c,g_1,g_2,P):P\in C_0\cap C_1\cap C_2\}$ is $\{(c,P,Q_1,Q_2):P,Q_i\in C,\ Q_i\ne P,\ Q_1\ne Q_2\}$ via $g_i=P/Q_i$, so $\chi(I)=(-1)(-2)(-3)(-4)=24$. As $t\le1$, $\chi(I)=TGG_1+GGG_1$, so $GGG_1=72$.

$TTT_0=28$ and $TTG_0=-192$: Lemma~\ref{lem:N3}.

$TGG_0$: the incidence $\{(c,g_1,g_2):g_1\in D_c,\ g_2\notin\{1,g_1\}\}$ of a tangent pair $(0,1)$ has $\chi=(-1)(-4)(-2)=-8$. By the $S_3$ symmetry, the sum over the strata of $\#\{T\text{-pairs}\}\cdot\chi$ is $3\cdot(-8)$, that is, $24+2\cdot48+3\cdot28-192-2\cdot192-48+TGG_0=-24$, so $TGG_0=396$.

$GGG_0$: the $k=3$ locus has $\chi=(-1)\cdot\chi((\Cs)^2\setminus1)\cdot\chi((\Cs)^2\setminus\{1,g_1\})=-2$, and the strata sum to it, so $GGG_0=-260$.
\end{proof}

\begin{lemma}\label{lem:N3}
$\chi(TTT_0)=28$ and $\chi(TTG_0)=-192$.
\end{lemma}

\begin{proof}
\emph{$TTT_0$.} Let $P_1=(x_1,y_1)$ and $P_3=(x_3,y_3)$ be the tangency points of the pairs $(0,1)$ and $(1,2)$ (the latter translated by $g_1^{-1}$), and $P_2=(x_2,y_2)$ that of the pair $(0,2)$. By Lemma~\ref{lem:pairtypes}, $g_1=c(x_1^2,y_1^2)$, $g_2/g_1=c(x_3^2,y_3^2)$, $g_2=c(x_2^2,y_2^2)$, so $x_2^2=c\,x_1^2x_3^2$ and $y_2^2=c\,y_1^2y_3^2$. Put $u=x_2/(x_1x_3)$, so $c=u^2$, and $\varepsilon=y_2/(uy_1y_3)\in\{\pm1\}$. The stratum is isomorphic to the set of $(u,\varepsilon,x_1,x_3)$ with $u\notin\{0,\pm1\}$, $x_1,x_3\notin R(u)=\{0,\infty,-1,-1/u^2,\pm1/u\}$, $ux_1x_3\notin R(u)$, and $P_2=(ux_1x_3,\varepsilon uy_1y_3)\in C$, where $y=-(1+x)/(1+u^2x)$. Clearing denominators, the last condition is
\[
(1+u^2x_1)(1+u^2x_3)(1+ux_1x_3)+\varepsilon u(1+x_1)(1+x_3)(1+u^3x_1x_3)=0.
\]
For $\varepsilon=-1$ the left side is $(u-1)(ux_1-1)(ux_3-1)(u^2x_1x_3-1)$, and every factor is nonzero under the exclusions. For $\varepsilon=1$ it is $(u+1)\,F_u(x_1,x_3)$ with
\[
F_u=u^4x^2z^2+u^3x^2z+u^3xz^2+(2u^3-2u^2+2u)xz+ux+uz+1\qquad(x=x_1,\ z=x_3),
\]
a polynomial of bidegree $(2,2)$. Clearing denominators is legitimate because $1+u^2x_1$, $1+u^2x_3$, $1+u^3x_1x_3$ do not vanish under the exclusions. Let $\bar E_u\subseteq\PP^1\times\PP^1$ be the closure of $\{F_u=0\}$, and $\psi(u)$ the Euler characteristic of its allowed part, i.e.\ the points with $x,z\notin R(u)$ and $xz\notin R'(u)=\{0,\infty,-1/u,-1/u^3,\pm1/u^2\}$.

\emph{Removed points.} Restricting $F_u$ to each excluded value gives, up to units for $u\notin\{0,\pm1\}$: at $x=-1$, $(uz-1)(u^2z+1)$; at $x=-1/u^2$, $(z+1)(uz-1)$; at $x=1/u$, $(z+1)(u^2z+1)$; at $x=-1/u$, $z$ (degree $1$, so also $z=\infty$); at $x=0$, $uz+1$ (and $z=\infty$); at $x=\infty$ the leading coefficient $u^3z(uz+1)$. By the symmetry $x\leftrightarrow z$ of $F_u$ the same holds for $z$, and on each curve $xz=r$, $r\in R'(u)\setminus\{0,\infty\}$, the restriction factors into linear forms whose roots are among the points already found. None of these restrictions vanishes identically. So $\bar E_u$ minus its allowed part is exactly the $12$ points
\[
(-1,\tfrac1u),\ (-1,-\tfrac1{u^2}),\ (-\tfrac1{u^2},\tfrac1u),\ (-\tfrac1u,0),\ (-\tfrac1u,\infty),\ (0,\infty)
\]
and their images under $x\leftrightarrow z$, and they are distinct, since the six values $-1$, $1/u$, $-1/u^2$, $-1/u$, $0$, $\infty$ are distinct for $u\notin\{0,\pm1\}$. Hence $\psi(u)=\chi(\bar E_u)-12$.

\emph{Singular fibers.} Eliminating $x,z$ from $F_u=\partial_xF_u=\partial_zF_u=0$ in each of the four affine charts of $\PP^1\times\PP^1$ (a Gr\"obner basis computation over $\mathbb Q[u]$) gives elimination ideals generated by $u^a(u-1)^2(u+1)^2(u-2)(2u-1)$. So for $u\notin\{0,\pm1,2,\tfrac12\}$ the curve $\bar E_u$ is a smooth curve of bidegree $(2,2)$, hence connected of genus one, and $\chi(\bar E_u)=0$. For $u=2$, $F_u=(4xz+2x+1)(4xz+2z+1)$, and for $u=\tfrac12$, $16F_u=(xz+2x+4)(xz+2z+4)$. In both cases the factors are smooth curves of bidegree $(1,1)$, each $\cong\PP^1$, meeting transversely in two points, $x=z=-(1\pm\sqrt{-3})/4$ and $x=z=-1\pm\sqrt{-3}$, respectively, which are not removed; so $\chi(\bar E_u)=2+2-2=2$. Therefore $\psi(u)=-12$, except $\psi(2)=\psi(\tfrac12)=-10$, and $\chi(TTT_0)=(-12)\chi(\Cs\setminus\{\pm1\})+2+2=28$.

\emph{$TTG_0$.} Fix which two pairs are tangent, say $(0,1)$ and $(0,2)$, with tangency points $P_1\ne P_2$, $g_i=c(x_i^2,y_i^2)$. Let $V_c=\Cs\setminus\{-1,-1/c,\pm c^{-1/2}\}$ and
\[
M=\{(c,x_1,x_2):c\ne0,1,\ x_i\in V_c,\ x_1\ne x_2\},\qquad\chi(M)=(-1)(-4)(-5)=-20.
\]
On $M$ the third relative position $h_{12}=(x_2^2/x_1^2,\,y_2^2/y_1^2)\ne1$ has type $T$ (the stratum $TTT_0$), type $G$ (our stratum, since $t=0$ automatically), or type $B$. Type $B$ means $x_2=-x_1$ or $y_2=-y_1$; the second is $x_2=\kappa(x_1)$ with $\kappa(x)=-((c+1)x+2)/(2cx+c+1)$, the involution of $\PP^1$ conjugate to $y\mapsto-y$ under $y=-(1+x)/(1+cx)$. Both $x\mapsto-x$ and $\kappa$ permute $\{\pm c^{-1/2}\}$; $\kappa$ fixes $-1$ and $-1/c$, and these are its only fixed points, so $x_2\ne x_1$ holds automatically on both branches. The two branches are disjoint (both would give $h_{12}=1$). The branch $x_2=-x_1$ requires $-x_1\in V_c$, i.e.\ $x_1\notin\{1,1/c\}$; the branch $x_2=\kappa(x_1)$ requires $\kappa(x_1)\in V_c$, i.e.\ $x_1\notin\{\kappa(0),\kappa(\infty)\}=\{-2/(c+1),-(c+1)/(2c)\}$. For $c\ne-1$ each of the two pairs $\{1,1/c\}$ and $\{-2/(c+1),-(c+1)/(2c)\}$ consists of two distinct points of $V_c$ (the pairs coincide at $c=-3$, which is harmless since the two branches are disjoint), so each branch has fiber $\chi=-6$. For $c=-1$ the points $1,1/c$ are $\pm1$, already excluded from $V_c$, and $\kappa(x)=1/x$ maps $V_c$ to itself, so each branch has fiber $\chi=-4$. Thus the type-$B$ part has $\chi=(-12)(-2)-8=16$, and
\[
\chi(TTG_0)=3\bigl(\chi(M)-16-\chi(TTT_0)\bigr)=3(-20-16-28)=-192.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k4}]
Adding the three cases,
\[
\omega_3=\{1{:}\,1,\,2{:}\,{-7},\,3{:}\,4,\,4{:}\,15,\,5{:}\,12,\,6{:}\,{-31},\,7{:}\,24,\,8{:}\,18,\,9{:}\,{-160},\,10{:}\,{-84},\,11{:}\,468,\,12{:}\,{-260}\},
\]
with $\sum_s\omega_3(s)=0=\chi((\Cs)^5)$, and~\eqref{eq:k4} gives the formula.
\end{proof}

\begin{remark}\label{rem:k4}
The only computer step in the proof of Lemma~\ref{lem:N3} is the elimination giving the singular fibers of $\bar E_u$; the factorizations stated there are checked by expanding. No reduction modulo primes is used. As independent checks (not used in the proof), point counts of the strata over $\mathbb F_p$ for $17\le p\le409$ fit $\#TTT_0=p^2-12p+36+\chi_{-3}(p)+T(p)$ exactly, where $\chi_{-3}$ is the quadratic character of $\mathbb Q(\sqrt{-3})$ and $T(p)=a_p(E)^2-(1+\chi_{-3}(p))p$ for the CM curve $E:y^2=x^3+1$; reading off virtual dimensions gives $1-12+36+1+2=28$. At $X=3$, two runs of numerical monodromy found $13747$ and $13745$ solutions; since monodromy gives a lower bound, this agrees with the predicted value $13747$ but does not certify it.
\end{remark}

\section{Further questions}\label{sec:open}

\begin{enumerate}
\item \emph{Cycles with no binary vertex.} For the cycle $C(3,3,3,X)$, slicing at the vertex of size $X$ gives a $3\times3$ marginal $A=BDC$, and Lemma~\ref{lem:Pr} pushes the columns of $DC$ forward through $B$. The resulting weights are not constant on the strata of the matroid of $\{e_0,e_1,e_2,a_0,a_1,a_2\}$, so a formula in the style of~\cite{SivarajanSP} needs finer incidence data. The values for $X=1$ and $X=2$ are $1$ and $2125$.
\item \emph{Hubs of sizes $(e,d)$.} $\mldeg K_{2,3}(e,d)$ is symmetric in $(e,d)$, but the slice at either hub sees only one of the two exponents. Is there a transfer operator in $e$ whose matrix elements are exponential polynomials in $d$?
\item \emph{Larger $K_4$.} For $K_4(X;e,2,2)$ with $e\ge4$ the integrand is still given by Lemma~\ref{lem:k4gamma}, and~\eqref{eq:k4ie} acquires higher multiple points. For neighbors of sizes $(3,3,2)$ and beyond, the curves $C_i$ are replaced by translates of hypersurfaces of higher degree.
\end{enumerate}

\section*{Acknowledgments}
The author expresses gratitude for the contributions of Claude Opus 5.5.

\end{document}